\documentclass[11pt,leqno]{amsart}
\usepackage[letterpaper,margin=1.04in,footskip=.36in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,aliascnt,microtype,enumitem,booktabs,longtable,array,tikz,tikz-cd,listings}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,pagebackref]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{bookmark}
\hypersetup{citecolor=OliveGreen,linkcolor=Mahogany,urlcolor=MidnightBlue,
pdfauthor={Rahul Ajit and Seungsu Lee},
pdftitle={Splinters and test ideals: three counterexamples}}
\allowdisplaybreaks
\numberwithin{equation}{section}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}\newtheorem{lemma}[lemma]{Lemma}\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}\newtheorem{proposition}[proposition]{Proposition}\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}\newtheorem{corollary}[corollary]{Corollary}\aliascntresetthe{corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{maintheorem}{Theorem}

\newcommand{\F}{\mathbf F}\newcommand{\FF}{\mathbf F}

\newcommand{\OO}{\mathcal O}
\newcommand{\EE}{\mathcal E}

\newcommand{\PP}{\mathbf P}
\newcommand{\m}{\mathfrak m}\newcommand{\mm}{\mathfrak m}

\newcommand{\JJ}{\mathfrak j}\renewcommand{\aa}{\mathfrak a}
\newcommand{\fg}{\mathrm{fg}}\newcommand{\abs}{\mathrm{abs}}

\DeclareMathOperator{\Spec}{Spec}\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Frac}{Frac}\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Sym}{Sym}\DeclareMathOperator{\Soc}{Soc}

\DeclareMathOperator{\divisor}{div}

\DeclareMathOperator{\Pic}{Pic}\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\Bl}{Bl}

\title[Splinters and test ideals]{Counterexamples in positive characteristics}
\author{ChatGPT and Claude, in collaboration with Rahul Ajit and Seungsu Lee}

\date{In progress, last revised on 5 November 2026}

\begin{document}

\begin{abstract}
AI found the following counterexamples (following human directions) to 3 important questions: For every prime $p$ we construct a smooth projective rational surface
that is globally $+$-regular, with anticanonical divisor nef but neither
big nor semiample. Its completed cone is a three-dimensional $F$-finite
splinter with regular punctured spectrum and embedding dimension six.
Both test ideals are the maximal ideal, so the cone is not weakly
$F$-regular. A discrepancy calculation by humans rules out every effective klt
boundary.
A separate four-dimensional complete normal local domain has distinct
big and finitistic test ideals. 

\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:introduction}
Let $R\subseteq S$ be a finite extension of domains of characteristic
$p>0$. An $R$-linear retraction $S\to R$ gives an injection
$M\to S\otimes_RM$ for every $R$-module $M$.
In particular, extending an ideal to $S$ and contracting it recovers the
original ideal. We call $R$ a \emph{splinter} if every finite domain
extension has a retraction. A splitting under a finite cover of a
proper scheme likewise gives injections on coherent cohomology.

Every strongly $F$-regular ring is a splinter. The proof comes from
the tight-closure methods of Hochster and Huneke
\cite{HH90,HH94,HH94Smooth}.
Singh proved that a locally excellent $\mathbb Q$-Gorenstein domain
of characteristic $p$ is $F$-regular if and only if it is a splinter
\cite[Theorem 1.1]{Singh99}.
Our completed cones are splinters with ideals that are not tightly
closed. They are necessarily non-$\mathbb Q$-Gorenstein.

\subsection{Finite covers and anticanonical positivity}
Smith used section rings to prove cohomology vanishing for nef line
bundles on globally $F$-regular projective varieties
\cite[Corollary 4.3]{Smith00}.
Schwede and Smith later proved that such varieties are of log Fano type
\cite[Theorem 1.1]{SS10}.

Now suppose only that every finite cover splits.
In characteristic $p$, Bhatt proved that this also gives derived
splittings under proper covers \cite[Theorem 1.4]{Bhatt12}.
Global $+$-regularity gives the corresponding formulation in mixed
characteristic \cite{BMP}.
The conjecture in \cite[Conjecture 6.17]{BMP} predicts an effective
boundary that keeps the pair globally $+$-regular and makes its
negative log canonical divisor ample.
Krah and Vial ask whether the anticanonical divisor is at least big
for a projective $\mathbb Q$-Gorenstein splinter
\cite[Conjecture 3.12]{KV}.

\begin{maintheorem}\label{thm:global}
For every prime $p$ there is a smooth projective globally $+$-regular
rational surface $X$ over an algebraically closed field of
characteristic $p$. Its anticanonical divisor $-K_X$ is nef but neither
big nor semiample. In particular, $X$ is not of Fano type.
\end{maintheorem}

For the smooth varieties here, global $+$-regularity with zero boundary
means that every finite surjective cover splits
\cite[Definition 6.1]{BMP}.
Since $X$ is not of Fano type, it is not globally $F$-regular.

Choose an ordinary plane cubic $E$ and its generic point $P$ over a
function field. Blow up $P,2P,\ldots,9P$.
The strict transform $C$ is anticanonical, has square zero, and has
nontorsion normal bundle. These are the classical nine-point examples
of nef nonsemiample divisors
\cite[\S2]{Totaro09}\cite[Example 5.7]{LafaceTesta13}.
We chose nine multiples of one point to get an additional property:
every integral curve other than $C$ meets $C$.

Pick a nontrivial \'etale $\F_p$-torsor on the ordinary curve $C$.
The boundary sequence sends its class to a nonzero element of
$H^2(X,\omega_X)$. To split a finite separable cover, we show that
this element stays nonzero after pullback.
If it vanished, connectedness of the inverse image of $C$ would give
a nontrivial \'etale $\F_p$-cover of $X$, contradicting rationality.
We use the nontorsion normal bundle to control ramification along $C$.

The same blowups can be made in a family.
Krah--Vial's result gives nonsplitting on its geometric closed fibers
\cite[Remark 11.6 and Proposition 11.10]{KV}, whereas our geometric
generic fiber is a splinter. The locus of geometric splinter fibers
is therefore a single generic point.

\subsection{The completed cone}
Take $L=H+C$, where $H$ is the pullback of a line on the plane.
This line bundle is ample. Form its full section ring and complete at
the vertex. The canonical ideal is the ideal of the cone over $C$.
Thus the elliptic cohomology class can also be studied in the local ring.

\begin{maintheorem}\label{thm:local}
For every prime $p$ there is a three-dimensional complete $F$-finite
normal Cohen--Macaulay local splinter $(R,\m)$ of characteristic $p$.
Its punctured spectrum is regular, its embedding dimension is six, and
\[
 \tau_b(R)=\tau_{\fg}(R)=\m.
\]
The ring fails weak $F$-regularity. There is no effective
$\mathbb Q$-divisor $\Delta$ for which $(\Spec R,\Delta)$ is klt.
\end{maintheorem}

The elliptic class survives every finite extension of $R$.
On the other hand, one degree-one multiplier kills all its
tensor-Frobenius transforms. We realize the latter relation in a fixed
finite-length module by a bounded-degree presentation. This gives an
ideal $I$ and an element $u$ with
\[
 I^F=I^+=I,\qquad u\in I^*\setminus I.
\]
Splitting gives the equality with plus closure.
The strict containment in tight closure proves failure of weak
$F$-regularity. Such a witness must use a nonparameter ideal.
Indeed, Smith identified tight and plus closure for ideals generated
by part of a system of parameters in an excellent local domain
\cite[Theorem 5.1]{Smith94}.
Her work also relates $F$-rationality to rational singularities
\cite{Smith97}.

Theorem~\ref{thm:local} answers the local expectation in
\cite[Remark 6.16]{BMP} and the klt-boundary question in
\cite[Question 5.10]{CEMS}.
Chiecchio, Enescu, Miller and Schwede prove the positive result when
the anticanonical algebra is finitely generated
\cite[Corollary 5.9]{CEMS}. For our cone that algebra cannot be
Noetherian. We also prove this directly.

The splitting argument for the completed cone needs more than splitting
of the projective surface. A finite extension of the completed ring
need not be graded. We normalize the vertex blowup in the finite
extension and prove connectedness by intersecting divisors on a resolution.

\subsection{The two test ideals}
For the complete normal $F$-finite local domains here, both test ideals
are annihilators of
closures of zero in the injective hull.
Big tight closure tests a relation in the whole hull.
Finitistic tight closure requires it to hold in one finite submodule,
chosen before the Frobenius iterate varies.

Lyubeznik and Smith studied this comparison and proved equality in
several settings, including isolated singularities \cite{LS01}.
The conjecture for rings essentially of finite type over a perfect
field is stated in \cite[Conjecture 5.14]{ST}.
Other equality results use numerical $\mathbb Q$-Gorensteinness or
bounds on local cohomology \cite{Takagi21,AHP24}.

\begin{maintheorem}\label{thm:gap}
For every prime $p$ there is a four-dimensional complete excellent
$F$-finite normal local domain $T$ of characteristic $p$ such that
\[
 \tau_b(T)\subsetneq\tau_{\fg}(T).
\]
\end{maintheorem}

We use a family of rank-two bundles on a curve over a complete DVR.
The generic bundle is periodic under curve Frobenius.
The special bundle is stable, but one of its Frobenius pullbacks is
unstable. Families with this variation of Frobenius behavior occur in
\cite{Laszlo,LP02,Duc,BrennerStabler13}.
In our family the cohomology has cyclic quotients
$k[[t]]/(t^{k_nq})$, with $k_n\to\infty$.

The class in the injective hull has denominator $t$.
Localizing in the \v Cech calculation kills the relative $t$-torsion.
A finite approximation keeps a denominator $t^N$, which becomes
$t^{Nq}$ under Frobenius.
We choose the principal part so that its prescribed Frobenius
multiples reach cyclic quotients of length $k_nq>Nq$.
For each fixed $N$, this happens at arbitrarily large $q$.
No one finite approximation can therefore support all the relations.
The calculation first gives an example for a pair.
Adjoining a root absorbs the ideal exponent into a ring equation
and gives distinct ordinary test ideals.

The ring $T$ is complete and non-Cohen--Macaulay, with imperfect
$F$-finite residue field. Its singular locus is nonisolated, as required
by the isolated-singularity equality in \cite{LS01}.

Section~\ref{pre:section} fixes the Frobenius and duality conventions.
In Sections~\ref{gl:section} and \ref{co:cone} we follow the same
elliptic class from the surface to its completed cone.
Sections~\ref{tc:section} and \ref{odd:modular} construct the
test-ideal discrepancy in characteristic two and in odd characteristic.

\section*{Human statement} All main ideas and constructions in this draft are either explicitly suggested or fully developed by AI. The humans (R. Ajit and S. Lee) asked specific questions and gave related directions, papers, and even precise result statements to AI so that it could explore those directions and construct counter-examples. In most cases, AIs (and humans) were successful. However, their mathematical details were quite incomprehensible to the humans. Currently, Ajit and Lee are carefully verifying AI's claims as well as improving the exposition and adding their personal human inputs. What follows is a very preliminary attempt to that. In particular, the humans think the math in this draft is correct. In the near future, with a better understanding, the humans think that they will be able to substantially improve the exposition, add and correct proper citations, and most importantly add precise human contribution (right definitions, for example) to this project. We will also add more precise human contributions to the existing material soon. We make this available to the world purely for mathematical reasons. The humans involved in this project can be contacted at 
\begin{itemize}
    \item \textbf{Rahul Ajit:} rahulajit@ku.edu
    \item \textbf{Seungsu Lee:} starlee@umich.edu
\end{itemize}

\section{Frobenius, duality, and splitting criteria}
\label{pre:section}

Over a complete local ring, we can test splitting on one socle
generator of the injective hull. We use the same hull to compare big
and finitistic tight closure.

\subsection{Frobenius and the two test ideals}

All rings are Noetherian and have characteristic $p>0$.
We call $R$ $F$-finite if the Frobenius map $F:R\to R$ is finite.
Fix a domain $R$ and set $q=p^e$.
In the restriction of scalars $F_*^eM$, the scalar $r$ acts by
$r\cdot F_*^em=F_*^e(r^qm)$. For extension of scalars we write
\[
        F_R^e(M)=R\otimes_{F^e,R}M,\qquad m^{[q]}=1\otimes m
\]
The left factor has its usual left action of $R$. Its right action is
through $r\mapsto r^q$, so $(rm)^{[q]}=r^qm^{[q]}$.
Restriction of scalars is exact, but tensor Frobenius is only right exact.
Even when $L\subset M$, the map $F_R^e(L)\to F_R^e(M)$ can have a kernel.
When $M$ carries a geometric Frobenius action, we write $F$ for its
additive map with $F(rm)=r^pF(m)$. Its $e$th iterate gives the
$R$-linear map $F_R^e(M)\to M$ sending $1\otimes m$ to $F^e(m)$.
On a curve defined over $\F_p$ and extended to $k[[t]]$, we use two
Frobenius maps. Curve Frobenius fixes $t$, while absolute Frobenius
sends $t$ to $t^p$.

Fix a nonzero ideal $\aa\subset R$, a real number $s\ge0$ and an
$R$-module $M$. We say that $v$ belongs to $0_M^{*\aa^s}$ if we can
pick one $c\in R\setminus\{0\}$ such that
\begin{equation}\label{pre:pair}
     c\,\aa^{\lceil sq\rceil}v^{[q]}=0
             \quad\text{in }F_R^e(M)\quad\text{for all }e\gg0.
\end{equation}
The equality must hold for each $a\in\aa^{\lceil sq\rceil}$ with the
same $c$. At $s=0$ we get ordinary tight closure $0_M^*$.
For the finitistic closure $0_M^{*\aa^s,\fg}$, take the union in $M$
of $0_L^{*\aa^s}$ over finite submodules $L\subset M$.
Functoriality puts this union in $0_M^{*\aa^s}$.
The finite submodule $L$ is chosen once, before $e$ varies
\cite{HH94,LS01,HY03,HT}.

For an ideal $I\subset R$, we have $I^*/I=0^*_{R/I}$.
Write $I^{[q]}$ for the ideal generated by $q$th powers of elements of $I$.
An element $u$ belongs to the Frobenius closure $I^F$ if
$u^q\in I^{[q]}$ for some $q=p^e$.
Let $R^+$ be the integral closure of $R$ in an algebraic closure of
its fraction field. The plus closure is $I^+=IR^+\cap R$.
An element of $I^+$ therefore lies in $IS$ for one finite domain
extension $R\subset S$ \cite{HH90,Smith94,SinghSep}.

Now let $(R,\m,k)$ be complete local and set $E=E_R(k)$. We use
\begin{equation}\label{pre:test}
  \tau_b(R,\aa^s)=\Ann_R(0_E^{*\aa^s}),\qquad
  \tau_{\fg}(R,\aa^s)=\Ann_R(0_E^{*\aa^s,\fg}).
\end{equation}
These are the big and finitistic test ideals for the complete normal
$F$-finite local domains considered here \cite{LS01,HT}.
We omit $\aa^s$ at $s=0$ and write $D_R(-)=\Hom_R(-,E)$.
Matlis duality makes the annihilators distinguish the two closures.

\begin{lemma}\label{pre:matlis}
Every submodule $N\subset E$ satisfies $N=0:_E\Ann_R(N)$.
Thus a strict inclusion of submodules of $E$ reverses to a strict
inclusion of their annihilators.
\end{lemma}
\begin{proof}
Completeness gives $D_R(E)=\End_R(E)=R$.
Restrict the endomorphisms to $N$. Since $E$ is injective, restriction
maps onto $D_R(N)$, with kernel $\Ann_R(N)$.
Dualizing $D_R(N)=R/\Ann_R(N)$ identifies $N$ with
$0:_E\Ann_R(N)$ by Matlis biduality
\cite[Tag 08Z9]{Stacks}.
\end{proof}

\begin{lemma}\label{pre:socle-splitting}
Let $B$ be a finite $R$-algebra. Pick $0\ne u\in\Soc E$. The unit
$R\to B$ splits as an $R$-module map if and only if
$1\otimes u\ne0$ in $B\otimes_R E$.
\end{lemma}
\begin{proof}
Since the socle is essential, the map
$E\to B\otimes_R E$, $v\mapsto1\otimes v$, is injective precisely when
$1\otimes u\ne0$. Its dual is evaluation at $1$, under
\[
 D_R(B\otimes_R E)=\Hom_R(B,D_R(E))=\Hom_R(B,R).
\]
Exactness and faithfulness of $D_R$ make injectivity equivalent to
surjectivity of evaluation. A functional taking $1$ to $1$ is the
required retraction.
\end{proof}

\subsection{Top local cohomology and finite stages}

Fix elements $x_1,\ldots,x_d$ in a Noetherian ring $R$. Put
$I=(x_1,\ldots,x_d)$ and $x=x_1\cdots x_d$. Write $[v/x^n]$ for
the top \v Cech class with numerator $v$ and denominator $x^n$.
In a $d$-dimensional local ring we can take the $x_i$ to be a full
system of parameters. Then $H^d_I$ is local cohomology with support
at the maximal ideal.

\begin{lemma}\label{pre:top-cech}
For a map $R\to S$ of Noetherian rings and any $R$-module $M$, we have
a natural isomorphism
\[
        S\otimes_R H^d_I(M)\simeq H^d_{IS}(S\otimes_R M).
\]
In particular, $F_R^e(H^d_I(M))\simeq H^d_I(F_R^e(M))$. Under this
isomorphism the tensor Frobenius class of $[v/x^n]$ is
$[v^{[q]}/x^{nq}]$.
\end{lemma}
\begin{proof}
Compute the top \v Cech cohomology as the cokernel of the last
differential. Tensoring preserves the cokernel and commutes with each
localization. Now take $R\to S$ to be $F^e:R\to R$. This replaces
each $x_i$ by $x_i^q$. The radical stays the same and the denominator
becomes $x^{nq}$.
\end{proof}

We can keep track of a denominator before tensoring by writing
\begin{equation}\label{pre:stages}
 H^d_I(M)=\varinjlim_n M/(x_1^n,\ldots,x_d^n)M,
 \qquad [v]_n\longmapsto[xv]_{n+1}.
\end{equation}
The image of $[v]_n$ is $[v/x^n]$.
For a finite submodule of the limit, lift the generators to stages.
The transition maps can have kernels, so the relations may hold only
at a later stage. The following lemma puts all the lifts at one stage.

\begin{lemma}\label{pre:stage}
Let $M_\infty=\varinjlim_i M_i$ be a filtered direct limit over a
Noetherian ring, and let $L$ be finitely generated. Every map
$L\to M_\infty$ factors through some $M_i$. Suppose also that for
finitely many elements of $L$ we prescribe representatives of their
images in stages of the system. We may take the factorization at a
common later stage where it agrees with each prescribed representative.
\end{lemma}
\begin{proof}
Pick a finite presentation of $L$ and lift its generators to a common
stage. Each defining relation is zero in the limit. Move far enough
in the system that all the finitely many relations vanish. This gives
a map from $L$. For each prescribed representative the difference from
its image under this map is also zero in the limit. Another common
stage kills these finitely many differences.
\end{proof}

Let $(R,\m,k)$ be a complete normal local domain of dimension $d$ with
canonical module $W$. The injective hull is
\begin{equation}\label{pre:canonical}
                   H^d_\m(W)\simeq E .
\end{equation}
Tensor the top \v Cech cokernel for $R$ with $W$ to get
$H^d_\m(W)=W\otimes_R H^d_\m(R)$. Local duality gives
$D_R(H^d_\m(R))=W$, even when the dualizing complex has cohomology in
other degrees \cite[Tags 0A81, 0DW3]{Stacks}. Hence
$D_R(H^d_\m(W))=\Hom_R(W,W)$. Now $W$ is rank one and reflexive,
so an endomorphism is multiplication by a rational function. Since
$W$ is invertible in codimension one, this function belongs to every
height-one local ring. Their intersection is $R$ by normality.
Thus $\Hom_R(W,W)=R$, and dualizing gives \eqref{pre:canonical}
without a Cohen--Macaulay hypothesis.

For the section-ring calculations, let $Y$ be projective over a field
or a complete DVR. Fix an ample invertible sheaf $L$ and
set $S=\bigoplus_{n\ge0}H^0(Y,L^n)$, so $Y=\Proj S$. For any graded
$S$-module $M$ and $i\ge1$ we have
\[
          [H^{i+1}_{S_+}(M)]_n=H^i(Y,\widetilde{M(n)}).
\]
For a section module of a coherent sheaf $\mathcal F$, the right side
is $H^i(Y,\mathcal F\otimes L^n)$. To see the shift by one, take the
degree-$n$ part of the augmented \v Cech complex on homogeneous
elements cutting out the irrelevant locus. Its localization terms
compute sections on the standard affine cover of $Y$
\cite[Ch.~III, \S5]{Hartshorne}. Over a DVR this computes local
cohomology in $S_+$. To reach the closed vertex we must also take
local cohomology in the uniformizer.

\subsection{Artin--Schreier classes}

\begin{lemma}\label{pre:as-surjectivity}
Let $k$ be algebraically closed of characteristic $p$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $F$ is $p$-semilinear on a finite-dimensional $k$-vector
space, then $F-1$ is onto. In particular this holds for the $p$th
power map on any finite-dimensional $k$-algebra, even with nilpotents.
\item If a Henselian local ring of characteristic $p$ has algebraically
closed residue field, then $b\mapsto b^p-b$ is onto. The same holds
for a finite product of such rings, and for a finite algebra over a
complete Noetherian local ring of characteristic $p$ with algebraically
closed residue field.
\end{enumerate}
\end{lemma}
\begin{proof}
Pick coordinates. In (i) the map is $v\mapsto A v^{[p]}-v$, with
differential $-I$ everywhere. It is \'etale, so its image is open.
Every nonempty fiber over a $k$-point has a $k$-point. The image on
$k$-points is therefore an open subgroup. Two nonempty open cosets
would intersect, so the subgroup is the whole vector group.
For (ii), solve $T^p-T-b=0$ first in the residue field. The derivative
is $-1$, so Hensel's lemma lifts the root. A finite algebra over the
given complete local ring is a finite product of complete local rings.
Their residue fields are finite extensions of the algebraically closed
residue field, hence equal to it. We can lift a root on each factor.
\end{proof}

Let $T$ be a scheme of characteristic $p$. If $F-1$ is onto on
$H^0(T,\OO_T)$, the Artin--Schreier sequence gives
\[
 H^1_{\mathrm{\acute et}}(T,\F_p)
   \simeq \ker\bigl(F-1:H^1(T,\OO_T)\longrightarrow H^1(T,\OO_T)\bigr)
\]
Thus each fixed coherent class determines a unique torsor class
\cite[Ch.~III, \S4]{Milne}. When we have to lift a fixed class along
a restriction map, we apply Lemma~\ref{pre:as-surjectivity}(i) to
the kernel of restriction.

\section{Finite covers of a rational surface with an elliptic anticanonical curve}
\label{gl:section}

Let $X$ be a smooth projective rational surface over an algebraically
closed field $k$ of characteristic $p>0$. We will split finite covers
by keeping a generator of $H^2(X,\omega_X)$ nonzero under pullback.
Here the coefficients upstairs are the pullback of $\omega_X$.
A smooth anticanonical curve $C$ lets us work on a curve instead:
its boundary sequence identifies $H^1(C,\OO_C)$ with $H^2(X,\omega_X)$.
When $C$ is ordinary, we can represent a generator by an \'etale
$\F_p$-torsor on $C$. A cover killing this class will then produce
a nontrivial \'etale cover of the rational surface $X$.

For this argument we need $\OO_C(C)$ to have degree zero and infinite
order. This makes every positive multiple of $C$ fixed, and later
controls ramification along $C$. We also need $C$ to meet every other
integral curve, so that ramification away from $C$ can be detected on
the inverse image of $C$.

\subsection{The nine points and their anticanonical curve}

Fix a prime $p$. Pick a smooth ordinary plane cubic $E$ over a finite
field $k_0$ of characteristic $p$, with a rational flex $O$ as origin.
We can make this choice for every $p$. For $p=2$ take
\[
             Y^2Z+XYZ=X^3+Z^3
\]
over $\F_2$. The point at infinity is smooth, and an affine singular
point would have $x=y=0$, which is not on the curve. The Weierstrass
coefficient $a_1=1$ gives a nonzero Hasse invariant
\cite[Ch.~V, \S4]{Silverman}.
For odd $p$ set $m=(p-1)/2$ and put
\[
             H_p(T)=\sum_{j=0}^m \binom{m}{j}^{\!2} T^j .
\]
For $a\ne0,1$, the Legendre cubic $y^2=x(x-1)(x-a)$ is ordinary if
and only if $H_p(a)\ne0$. Indeed, the coefficient of $x^{p-1}$ in
$[x(x-1)(x-a)]^m$ is its Hasse invariant $(-1)^mH_p(a)$
\cite[Ch.~V, \S4]{Silverman}.
For $p\ge5$, the set $\F_p\setminus\{0,1\}$ has $p-2>m$ elements.
Since $\deg H_p=m$, some $a$ is not a root of $H_p$.
For $p=3$ take $a\in\F_9$
with $a^2=-1$. Then $H_3(a)=1+a\ne0$.

To obtain nine points with a sum of infinite order, take the generic
point $P\in E(k_0(E))$ and set $k=\overline{k_0(E)}$. This field is
perfect and $F$-finite. Multiplication by any nonzero integer $b$ is finite
and surjective on $E$, even if $p$ divides $b$
\cite[Ch.~III, \S4]{Silverman}. Thus $[b]P\ne O$.
In particular $P,2P,\ldots,9P$ are distinct. Blow up these points and let $C$
be the strict transform of $E$:
\[
 \pi:X=\Bl_{P,2P,\ldots,9P}\PP^2_k\longrightarrow\PP^2_k,
 \qquad C=\widetilde E .
\]
We identify $C$ with $E_k$ by $\pi$. Write $H$ for the pullback of a
line and $E_j$ for the exceptional curve over $jP$. The blowup formula gives
\begin{equation}\label{gl:surface}
 C\sim -K_X\sim 3H-\sum_{j=1}^9 E_j,
 \qquad C^2=0,\qquad C\cdot E_j=1 .
\end{equation}
Now restrict this divisor to $C$. Since the flex line cuts out $3O$
on $E$, the normal bundle is
\[
 N:=\OO_C(C)\simeq\OO_E\Bigl(9[O]-\sum_{j=1}^9[jP]\Bigr).
\]
Under $\Pic^0(E_k)\simeq E_k$ this line bundle is the point $[-45]P$.
Thus $N$ has infinite order. For the relation between this normal
bundle and semiampleness on a nine-point blowup, see
\cite[discussion after Theorem~2.1]{Totaro09} and
\cite[Example~5.7]{LafaceTesta13}. The choice of successive multiples
of $P$ also controls intersections with every other curve.

\begin{lemma}\label{gl:strict}
The divisor $C$ is nef. Every integral curve $A\ne C$ on $X$ satisfies
$C\cdot A>0$, and $h^0(X,\OO_X(nC))=1$ for every $n\ge0$.
\end{lemma}
\begin{proof}
The exceptional curves satisfy $C\cdot E_j=1$ by \eqref{gl:surface}.
Every other integral curve $A\ne C$ is the strict transform of an
integral plane curve $A_0\ne E$ of degree $d>0$.
Set $m_j=\operatorname{mult}_{jP} A_0$. Smoothness of $E$ makes the
local intersection multiplicity at $jP$ at least $m_j$. B\'ezout gives
\[
               C\cdot A=3d-\sum_{j=1}^9m_j\ge0 .
\]
If equality holds, the full intersection divisor on $E$ is
$\sum_jm_j[jP]\sim3d[O]$. The group law gives $[\sum_j j m_j]P=O$.
But $\sum_jm_j=3d>0$, so $\sum_j j m_j$ is a positive integer.
This contradicts the infinite order of $P$. Hence $C\cdot A>0$ for
$A\ne C$, and $C^2=0$ completes the nefness assertion.

Write $s_C$ for the defining section. For $n>0$ restrict to $C$ to get
\[
 0\longrightarrow\OO_X((n-1)C)
 \xrightarrow{\ s_C\ }\OO_X(nC)\longrightarrow N^n\longrightarrow0.
\]
Since $N^n$ is nontrivial of degree zero, it has no nonzero section.
Thus multiplication by $s_C$ identifies the two spaces of global
sections. Induction from $H^0(X,\OO_X)=k$ gives $h^0(X,\OO_X(nC))=1$.
\end{proof}

For $n>0$, the linear system $|nC|$ consists of $nC$ alone, so $C$
is neither big nor semiample. To rule out a Fano boundary, take any
effective $\mathbb Q$-divisor $\Delta$. Nefness of $C$ gives
\begin{equation}\label{gl:nofano}
          -(K_X+\Delta)\cdot C=-\Delta\cdot C\le0 .
\end{equation}
This excludes ampleness of $-(K_X+\Delta)$, since an ample divisor
has positive intersection with $C$.

\subsection{Frobenius and the boundary class}

Write $F$ for absolute Frobenius. We need a Frobenius splitting to
handle purely inseparable covers. Ordinarity of $C$ gives this
splitting, as in Krah--Vial's cubic blowup criterion
\cite[Remark~11.6]{KV}. We include the calculation to fix the boundary
map used for separable covers. Ordinarity will also let us choose the
torsor on $C$.

\begin{proposition}\label{gl:fsplit}
The surface $X$ is Frobenius split and is not globally $F$-regular.
\end{proposition}
\begin{proof}
Take $\omega_X=\OO_X(-C)$. Since $X$ is a blowup of the plane at
smooth points, $H^1(X,\OO_X)=H^2(X,\OO_X)=0$. The boundary sequence
therefore gives an isomorphism
\begin{equation}\label{gl:boundary}
 0\longrightarrow\OO_X(-C)\longrightarrow\OO_X
 \longrightarrow\OO_C\longrightarrow0,\qquad
 \delta:H^1(C,\OO_C)\xrightarrow{\ \sim\ }H^2(X,\omega_X).
\end{equation}
Consider $p$th powers $\OO_X(-C)\to F_*\OO_X(-pC)$ followed by the
inclusion into $F_*\OO_X(-C)$. We compute the induced map on $H^2$
using \eqref{gl:boundary}. On the quotients, these maps take $p$th
powers $\OO_C\to F_*\OO_{pC}$ and then restrict to $F_*\OO_C$. The kernel
of $\OO_{pC}\to\OO_C$ has successive quotients $N^{-j}$ for
$1\le j\le p-1$. These nontrivial degree-zero bundles have vanishing
$H^0$ and $H^1$ by Serre duality on $C$. The quotient composite is
absolute Frobenius on $\OO_C$. Naturality of $\delta$ now identifies
our map on $H^2(X,\omega_X)$ with Frobenius on $H^1(C,\OO_C)$.
It is nonzero because $C$ is ordinary.

The inclusion $\OO_X(-pC)\to\OO_X(-C)$ is multiplication by
$s_C^{p-1}:\omega_X^p\to\omega_X$. Finite duality for $F$ associates to
this section of $\omega_X^{1-p}$ an $\OO_X$-linear map
$F_*\OO_X\to\OO_X$. By the trace criterion its value at $1$ is nonzero
exactly when our map on $H^2$ is nonzero \cite[\S1.3]{BrionKumar}.
Its value lies in $H^0(X,\OO_X)=k$, so scaling gives a splitting.

To exclude global $F$-regularity, pick an effective ample divisor $A$.
The same duality identifies
maps $F^e_*\OO_X(A)\to\OO_X$ with sections of
$\OO_X((p^e-1)C-A)$, with the Frobenius action on scalars on the
section side. This divisor has intersection $-A\cdot C<0$ with the
nef curve $C$, so it has no nonzero sections. Hence no $e$ gives the
retraction required for this $A$.
\end{proof}

\subsection{Finite \'etale covers of the complement}

Take a finite cover \'etale off $C$. Before using Abhyankar's lemma,
we must rule out wild ramification along $C$. We do this with a
two-form having a simple pole on $C$. Adjunction determines its pole
order upstairs, and its residue proves tameness. We can then read the
ramification index on an exceptional curve.

\begin{lemma}\label{gl:complement}
Every connected finite \'etale cover of $U=X\setminus C$ has degree one.
\end{lemma}
\begin{proof}
Fix a connected finite \'etale cover $U'\to U$. Since $U$ is regular
and connected, $U'$ is integral. Normalize $X$ in $k(U')$ to obtain
a finite cover $Z\to X$. Pick a projective resolution $V\to Z$
which is an isomorphism over $U'$ \cite{Lipman}.
Write $g:V\to X$ for the composite and set $D=g^*C$.
The projection formula gives nefness of $D$ and $D^2=0$.
It also gives $D\cdot\Gamma=0$ for each prime component $\Gamma$ of
$D$, since $g_*\Gamma$ is zero or a multiple of $C$.
Now pick a rational two-form $\theta$ with divisor $-C$, using
\eqref{gl:surface}. Its pullback is nonzero because $k(U')/k(X)$ is
separable. Set $K_V=\divisor(g^*\theta)$. The map is \'etale over
$U'$, so $K_V$ is supported on $D$ and $K_V\cdot D=0$.

We first check that each connected component of $\Supp D$ contains
a curve dominating $C$. Every component of the finite inverse image
of $C$ on $Z$ dominates $C$. An exceptional curve above a point of
this inverse image lies in a connected fiber, since $Z$ is normal.
By properness the fiber meets the strict transform of a curve through
that point. This proves the claim. Moreover, every curve dominating
$C$ has positive geometric genus. Otherwise its normalization would
give a nonconstant map $\PP^1\to C$, contrary to L\"uroth's theorem,
also for an inseparable map.

We can now contract all smooth rational $(-1)$-curves in $\Supp D$.
None dominates $C$, so each contraction is over $X$. Each Castelnuovo
contraction leaves a smooth projective surface and decreases its
Picard number, so the process stops. Keep the names $V,g,D,K_V$.
The projection formula still gives $D\cdot\Gamma=0$ on the boundary
and $K_V\cdot D=0$. The contractions have connected fibers and preserve
curves dominating $C$. Thus each connected component of the new
boundary still contains such a curve.

We next show $K_V\cdot\Gamma\ge0$ for each prime component $\Gamma$
of $D$. Hodge index gives $\Gamma^2\le0$: the nonzero nef class $D$
has square zero and is orthogonal to $\Gamma$. If $\Gamma^2=0$,
the equality $D\cdot\Gamma=0$ also forces $\Gamma$ to miss every other
component. Adjunction gives
\[
                K_V\cdot\Gamma=2p_a(\Gamma)-2-\Gamma^2 .
\]
This is nonnegative when $p_a(\Gamma)\ge1$. If $p_a(\Gamma)=0$, the
curve is smooth rational and cannot have square $-1$, by our
contractions. It cannot have square zero either: it would be a whole
connected component with no curve dominating $C$. Thus
$\Gamma^2\le-2$, and the inequality follows in this case as well.

Since $K_V\cdot D=0$, summing with the positive coefficients of $D$
now gives $K_V\cdot\Gamma=0$ for every $\Gamma$. In each connected
component pick a prime $B$ dominating $C$. Its positive geometric
genus and adjunction force $p_a(B)=1$ and $B^2=0$. The arithmetic
and geometric genera agree, so $B$ is smooth. Its square zero makes
it miss all other components. We obtain
\[
        D=\sum_i e_i B_i, \qquad  K_V=\sum_i b_i B_i ,
\]
where the $B_i$ are disjoint smooth elliptic curves mapping finitely
onto $C$ by $h_i=g|_{B_i}$. Any curve contracted by $g$ would lie
in this boundary, which has no contracted curves. Hence $g$ is proper
and quasi-finite, so finite. Thus $V$ is the normalization $Z$.

To find the pole order along $B_i$, set $N_i=\OO_{B_i}(B_i)$.
Restricting $D$ gives $N_i^{e_i}\simeq h_i^*N$. The norm of $h_i^*N$
is $N^{\deg h_i}$, even when $h_i$ is inseparable, so $N_i$ has
infinite order. Adjunction gives
\[
           \OO_{B_i}\simeq\omega_{B_i}
           \simeq\OO_{B_i}(K_V+B_i)\simeq N_i^{b_i+1}.
\]
The infinite order of $N_i$ forces $b_i=-1$. Thus $g^*\theta$ has
a simple pole along every $B_i$.

Now compute its residue at the generic point of $B_i$. Pick a local
equation $x$ of $C$. Lift a separating parameter $\bar y$ of $k(C)/k$
to an element $y$ of the DVR downstairs. Then
$\theta=u\,(dx/x)\wedge dy$ for a unit $u$. Upstairs write
$x=a z^{e_i}$, with $a$ a unit and $z$ a uniformizer. We get
\[
 g^*\theta
 =g^*u\left(e_i\frac{dz}{z}+\frac{da}{a}\right)\wedge d(g^*y),
 \qquad
 \operatorname{res}_{B_i}(g^*\theta)
 =\overline{g^*u}\,e_i\,d(h_i^*\bar y).
\]
For a smooth divisor on a smooth surface, residue identifies
two-forms with at most a simple pole, modulo regular two-forms, with
one-forms on the divisor. Since our pole has order exactly one, the
displayed residue is nonzero. Thus $p\nmid e_i$ and
$d(h_i^*\bar y)\ne0$ in $\Omega^1_{k(B_i)/k}$. The second condition
makes $k(B_i)$ separable over $k(\bar y)$, hence over $k(C)$.
Together these conditions prove tameness at the DVR.

We use an exceptional curve $E_j\simeq\PP^1$ to determine the indices.
It meets $C$ transversely at a single point $Q$. Pull the cover back
to $E_j\setminus\{Q\}$ and normalize $E_j$ in each connected component.
Tameness at the generic point of the regular divisor $C$ lets us apply
Abhyankar's lemma \cite[Tag 0EYG]{Stacks}. Strictly locally at $Q$,
the cover has sheets $T^e=x$, with $e$ prime to $p$ and $x$ a local
equation for $C$. The restriction of $x$ to $E_j$ is a uniformizer,
so each sheet keeps its ramification index $e$ on $E_j$.
The resulting curve covers are tame and branch only at $Q$.
For a connected component of degree $n$ with $r$ points over $Q$,
Riemann--Hurwitz over the algebraically closed field gives
\[
                 2g-2=-2n+(n-r)=-n-r .
\]
Since $g\ge0$ and $n,r\ge1$, this forces $n=r=1$.
Each $B_i$ maps onto $C$, so its index occurs on a sheet over $Q$.
Thus every $e_i=1$. The residue extensions are already known to be
separable. Purity of the branch locus now makes the normalization
\'etale over all of $X$ \cite[Tag 0BMB]{Stacks}.

It remains to exclude a nontrivial connected finite \'etale cover of
$X$. Away from the exceptional curves, $X$ is the plane minus finitely
many points. The cover stays integral on this open, and purity extends
it to a finite \'etale cover of $\PP^2$ by normalization.
Pull back a line. Its inverse image is ample and is a disjoint union
of curves \'etale over $\PP^1$, each a copy of $\PP^1$.
Each component has positive square: it meets the ample pullback
positively and misses all the other components. Hodge index allows
only one such component, so the cover has degree one.
\end{proof}

\subsection{Connectedness of the boundary on an arbitrary finite cover}

Now allow branching away from $C$. We want the inverse image of $C$
to remain connected. On a Galois cover, inertia away from $C$ will
fix each connected component. The action on components then gives an
\'etale cover of $X\setminus C$, which Lemma~\ref{gl:complement} rules out.

\begin{lemma}\label{gl:connected}
Let $f:W\to X$ be finite and surjective, with $W$ a normal integral
surface. Then the support of $D=f^*C$ is connected.
\end{lemma}
\begin{proof}
First assume $k(W)/k(X)$ is Galois, with group $G$. Write
$D=D_1+\cdots+D_s$, where $D_i$ is the part on one connected
component of $\Supp D$, retaining all multiplicities.
Each $D_i$ is Cartier even if $W$ is singular. Indeed, use the ideal
of $D$ off the other parts and the unit ideal off $\Supp D_i$.
These ideals agree on their overlap.

To compare the $D_i$ numerically, pick a projective resolution
$\rho:V\to W$ and set $\widetilde D_i=\rho^*D_i$,
$\widetilde D=\rho^*D$. The $\widetilde D_i$ have disjoint supports.
Projection to $X$ shows that $\widetilde D$ is nef of square zero
and has degree zero on every component of its support. Thus
\[
     \widetilde D\cdot\widetilde D_i=\widetilde D_i^2=0 .
\]
Hodge index now gives $\widetilde D_i\equiv\lambda_i\widetilde D$.
Indeed, on the orthogonal complement of a nonzero isotropic vector,
the intersection form is negative semidefinite with radical its span.
Intersecting with an ample class gives $\lambda_i>0$.

Take a prime curve $B$ on $W$ over a curve $A\ne C$, and write
$\widetilde B$ for its strict transform. Lemma~\ref{gl:strict} gives
\[
 D_i\cdot B
 =\widetilde D_i\cdot\widetilde B
 =\lambda_i [k(B):k(A)](C\cdot A)>0 .
\]
Thus $B$ meets every connected component of $D$; no separability of
$k(B)/k(A)$ is needed. The inertia group $I_B$ stabilizes $B$ and
acts trivially on $k(B)$, so it fixes the reduced curve $B$ pointwise.
It fixes a point of each $B\cap\Supp D_i$, and therefore preserves
each connected component.

Let $J$ be the kernel of the action on components. We have
$I_B\subset J$ for every prime divisor over $U$. Inertia in
$k(W)^J/k(X)$ is the image of inertia in $G$ \cite[Tag 0BU7]{Stacks}.
Thus the normalization is \'etale in codimension one over $U$,
and purity makes it \'etale over $U$. It is integral, so
Lemma~\ref{gl:complement} gives $J=G$.
On the other hand, $G$ acts transitively on primes over the generic
point of $C$ \cite[Tag 09E3]{Stacks}. Every connected component contains
such a prime, since $f$ is finite and $D$ is Cartier.
The action on components is therefore both trivial and transitive,
which means $s=1$.

For a separable extension, take a Galois closure. Its connected
boundary maps onto $\Supp D$, proving connectedness there.
For the general case, let $L_s$ be the maximal separable subextension
of $k(W)/k(X)$ and let $W_s$ be its normalization over $X$.
Pick $q=p^e$ with $k(W)^q\subset L_s$. On an affine open of $X$,
the $q$th power of an integral element is still integral and belongs
to $L_s$, hence to its normalization. Thus $W\to W_s$ is radicial.
It is also finite and surjective, so it is a universal homeomorphism.
The connected boundary on $W_s$ therefore has connected inverse image
on $W$.
\end{proof}

\subsection{Persistence of the cohomology class on separable covers}

We need a Frobenius-fixed class on $C$ to obtain an \'etale torsor.
Pick $0\ne v\in H^1(C,\OO_C)$. This space is one-dimensional, and
ordinarity gives $Fv=cv$ with $c\ne0$. Pick $t\in k^\times$ with
$t^{p-1}=c^{-1}$; then $F(tv)=tv$. Fix such a nonzero class $\alpha$
and use \eqref{gl:boundary} to set
\[
            \eta=\delta(\alpha)\in H^2(X,\omega_X)
\]
The Artin--Schreier sequence $0\to\F_p\to\OO\xrightarrow{F-1}\OO\to0$
in the \'etale topology gives an \'etale $\F_p$-torsor $C'\to C$
representing $\alpha$ \cite[Ch.~III, \S4]{Milne}. Its class is unique
because $F-1$ is onto on $H^0(C,\OO_C)=k$, and nontrivial because
$\alpha\ne0$. Since $\F_p$ has prime order, a nontrivial torsor has
full monodromy. Thus $C'$ is connected.

\begin{lemma}\label{gl:as}
If $F$ is a $p$-semilinear endomorphism of a finite-dimensional
$k$-vector space $M$, then $F-1:M\to M$ is onto. For any proper
$k$-scheme $T$, the map $H^1_{\mathrm{\acute et}}(T,\F_p)\to H^1(T,\OO_T)$
identifies its source with the Frobenius-fixed classes. This holds also
for nonreduced $T$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{pre:as-surjectivity}(i) for the first assertion.
For proper $T$, it also applies to the finite-dimensional algebra
$H^0(T,\OO_T)$, including its nilpotents. The Artin--Schreier sequence
then gives the second assertion, using the comparison of \'etale and
coherent cohomology for $\OO_T$.
\end{proof}

\begin{proposition}\label{gl:character}
Let $f:Y\to X$ be a finite generically separable cover with $Y$ normal
and integral. The pullback of $\eta$ to $H^2(Y,\OO_Y(-f^*C))$ is
nonzero.
\end{proposition}
\begin{proof}
Suppose $f^*\eta=0$ and set $D=f^*C$, with its scheme structure.
Since $Y$ is integral and dominates $X$, the divisor $D$ is effective
Cartier. Its boundary sequence is
\[
       0\longrightarrow\OO_Y(-D)\longrightarrow\OO_Y
       \longrightarrow\OO_D\longrightarrow0 .
\]
Naturality sends the pullback $\alpha_D$ of $\alpha$ to $f^*\eta=0$.
Thus $\alpha_D$ lifts to some $\beta\in H^1(Y,\OO_Y)$.
To obtain a torsor on $Y$, we must make this lift Frobenius fixed.
Set
\[
           M=\ker\bigl(H^1(Y,\OO_Y)\to H^1(D,\OO_D)\bigr)
\]
The kernel is Frobenius stable and finite-dimensional by properness.
Since $\alpha_D$ is fixed, $(F-1)\beta\in M$. Lemma~\ref{gl:as} gives
$v\in M$ with $(F-1)v=(F-1)\beta$, so $\beta-v$ is a fixed lift.

Take the corresponding \'etale $\F_p$-torsor on $Y$. Its restriction
to $D$ and the pullback of $C'$ have the same coherent class
$\alpha_D$. They are isomorphic by Lemma~\ref{gl:as}, applied to the
possibly nonreduced divisor $D$. In particular we use surjectivity of
$F-1$ on its global functions.
Pick a connected component of the torsor. It is normal and surjects
onto $Y$; the tautological section trivializes the torsor on this
component. Normalize $X$ in a Galois closure of its function field
over $k(X)$. These extensions are all separable.
Write $f_W:W\to X$ for the resulting Galois cover, set $D_W=f_W^*C$,
and let $G=\operatorname{Gal}(k(W)/k(X))$. The section on $D_W$ gives
\[
             \phi:D_W\longrightarrow C'
             \quad\text{over } C
\]

For $g\in G$, the difference between $\phi\circ g$ and $\phi$ is
a map from $D_W$ to the constant group $\F_p$. Connectedness from
Lemma~\ref{gl:connected} makes this difference a constant $\lambda(g)$.
Composition in $G$ shows that $\lambda:G\to\F_p$ is a homomorphism.
To prove it is nonzero, we examine the reduced generic fiber over $C$.

Let $\xi$ be the generic point of $C$ and set $A=\OO_{X,\xi}$,
$\kappa=k(C)$. The integral closure $B$ of $A$ in $k(W)$ is a finite
semilocal normal domain with $B^G=A$. Its reduced residue algebra is
\[
 R=(B\otimes_A\kappa)_{\mathrm{red}}
       =\prod_{\mathfrak q\mid \mathfrak m_A}\kappa(\mathfrak q).
\]
We claim that every element of $R^G$ is purely inseparable over
$\kappa$. Pick $b\in R^G$ and a lift $\widetilde b\in B$.
The orbit polynomial $\prod_{g\in G}(Z-g\widetilde b)$ has
coefficients in $A$ and reduces to $(Z-b)^{|G|}$ in $R[Z]$, since
$b$ is fixed. Write $|G|=p^a m$ with $p\nmid m$. Then
\[
       (Z-b)^{|G|}=(Z^{p^a}-b^{p^a})^m .
\]
The coefficient of $Z^{|G|-p^a}$ is $-m b^{p^a}$, so $b^{p^a}$
lies in the diagonal copy of $\kappa$. This proves the claim.
If $\lambda=0$, then $\phi$ is $G$-invariant. On the reduced
generic fiber it gives a unital $\kappa$-algebra map $k(C')\to R^G$.
This embeds the nontrivial separable extension $k(C')/\kappa$ in
$R^G$, contradicting the claim. Hence $\lambda\ne0$.

We finish by showing that every divisorial inertia group lies in
$\ker\lambda$. Take a prime curve $B_0$ on $W$. Its inertia fixes
the reduced curve $B_0$ pointwise. If $B_0$ lies over $C$, pick a
closed point on $B_0\subset\Supp D_W$. Otherwise set $A_0=f_W(B_0)$.
We have
\[
       D_W\cdot B_0=[k(B_0):k(A_0)]\, C\cdot A_0>0
\]
by Lemma~\ref{gl:strict}, so $B_0\cap\Supp D_W$ has a closed point.
In either case we have a $k$-point of $D_W$ fixed by inertia.
For an inertia element $g$, evaluate $\phi$ and $\phi\circ g$ at
this point. They agree, and the free action on the fiber of $C'$
forces $\lambda(g)=0$.
The degree-$p$ extension defined by $\ker\lambda$ therefore has
trivial inertia at every divisor. Purity, as in
Lemma~\ref{gl:connected}, gives a connected finite \'etale cover of
$X$ of degree $p$. Lemma~\ref{gl:complement} proved that $X$ has no
such cover. This contradiction proves $f^*\eta\ne0$.
\end{proof}

\subsection{Retractions and the purely inseparable part}

\begin{proposition}\label{gl:allcovers}
For every finite surjective morphism $f:Y\to X$, the unit map has an
$\OO_X$-linear retraction $f_*\OO_Y\to\OO_X$.
\end{proposition}
\begin{proof}
First assume $Y$ is normal integral and $f$ is generically separable.
Set $M=f_*\OO_Y$. For the duality calculation, we first check that
$M$ is locally free.
Fix a point of $X$ and choose parameters in its regular local ring.
Finiteness and equality of local dimensions make them parameters at
each point upstairs. Those local rings are normal of dimension at
most two, hence Cohen--Macaulay. The parameters therefore form a
regular sequence upstairs and on the localized finite module $M$.
Auslander--Buchsbaum gives projective dimension zero, as required.

Now we seek a functional on $M$ taking $1$ to $1$. Finiteness and
the projection formula identify the pullback in
Proposition~\ref{gl:character} with
\[
 H^2(X,\omega_X)\longrightarrow H^2(X,M\otimes\omega_X)
\]
induced by the unit $\OO_X\to M$. Serre duality on $X$ gives
\begin{equation}\label{gl:evaluation}
 H^0(X,\mathcal H\!om_X(M,\OO_X))
       \longrightarrow H^0(X,\OO_X)=k,
       \qquad \psi\longmapsto\psi(1).
\end{equation}
Finite duality gives the same evaluation: it identifies $f_*\omega_Y$
with $\mathcal H\!om_X(M,\omega_X)$ and the counit with evaluation
at $1$ \cite{Har66}. Proposition~\ref{gl:character} says that the map
on $H^2$ is nonzero on its one-dimensional source. Thus
\eqref{gl:evaluation} is onto. Pick $\psi$ with $\psi(1)=1$ to split
the cover.

Keep $Y$ normal integral, but allow $L=k(Y)$ to be inseparable over
$k(X)$. Let $X_s\to X$ be the normalization in the maximal separable
subfield $L_s$ of $L/k(X)$, and write $M_s$ for its algebra on $X$.
Pick $q=p^e$ with $L^q\subset L_s$. The integrality calculation at the
end of Lemma~\ref{gl:connected} shows that $q$th powers lie in this
normalization on each affine open of $X$. These power maps give
\[
                  f_*\OO_Y\longrightarrow F^e_*M_s,
                  \qquad b\longmapsto F^e_*(b^q),
\]
which is $\OO_X$-linear because scalars act by $q$th powers on the
target. Follow it by $F^e_*r$, where $r:M_s\to\OO_X$ is the separable
retraction, and then by the iterated Frobenius splitting
$\sigma_e:F^e_*\OO_X\to\OO_X$ from Proposition~\ref{gl:fsplit}.
This composite takes $1$ to $1$, so it splits the unit.

Finally, for any finite surjective $Y\to X$, pick an irreducible
component dominating $X$ and normalize its reduced structure.
This gives a finite normal integral cover $f':Y'\to X$ factoring
through $Y$. Compose $f_*\OO_Y\to f'_*\OO_{Y'}$ with the retraction
for $Y'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:global}]
The construction works for every $p$ and gives a smooth projective
rational surface $X$. Every finite cover splits by
Proposition~\ref{gl:allcovers}, which is global $+$-regularity with
zero boundary \cite[Definition~6.1]{BMP}. Lemma~\ref{gl:strict} makes
$-K_X\sim C$ nef with every positive multiple fixed, hence neither
big nor semiample. Equation~\eqref{gl:nofano} excludes every Fano
boundary.
\end{proof}

\section{The completed cone over the rational surface}\label{co:cone}

We now use the surface $X$ to construct a local splinter. Write $H$
for the pullback of a line and $C$ for the strict transform of the
ordinary cubic. We have $C=-K_X$ and $C^2=0$, but $C$ meets every
other integral curve. Moreover, $h^0(X,mC)=1$ for $m\ge0$ by
Lemma~\ref{gl:strict}. To form the cone, set $L=H+C$ and take
\[
 S=\bigoplus_{n\ge0} H^0(X,\mathcal O_X(nL)),\qquad
 \mathfrak m_S=S_+,\qquad R=\widehat{S_{\mathfrak m_S}},\qquad
 \mathfrak m=\mathfrak m_SR.
\]
Thus $R$ is the completion at the vertex of the full section ring.
We use additive notation for line bundles and omit $\mathcal O_X$ in
cohomology. The cone over $C$ defines a canonical ideal $J$. Its
boundary map sends the elliptic class on $C$ to a socle generator
of the injective hull of $k$.

We will follow this generator in two different maps. Under tensor
Frobenius, one nonzero element kills all its images, already in a
fixed finite module. This proves failure of weak $F$-regularity.
Under a finite extension, the generator must stay nonzero to prove
the splinter assertion of Theorem~\ref{thm:local}. For this we use
connectedness of the inverse image of $C$ on every finite normal
integral cover of $X$ (Lemma~\ref{gl:connected}).

\subsection{The section ring and its canonical ideal}

First check that $L$ is ample and globally generated. Both $H$ and
$C$ are nef, and $L^2=7$, $L\cdot C=3$. Every other integral curve
meets $C$, so Nakai--Moishezon gives ampleness. Off $C$, the sections
$s_CH^0(X,H)$ generate $L$, where $s_C$ cuts out $C$.
On $C$, the restriction $H^0(X,L)\to H^0(C,L|_C)$ is onto:
the blowup map gives $H^1(X,H)=0$. Now $L|_C$ has degree three,
so these sections embed $C$ as a plane cubic.

\begin{lemma}\label{co:ring}
The ring $S$ is a normal Cohen--Macaulay domain of dimension three.
Six elements of degree one generate $S$. Their relations are generated
in degrees at most three. The Hilbert series is
\[
 \operatorname{Hilb}_S(z)=\frac{1+3z+3z^2}{(1-z)^3}.
\]
It is Frobenius split and is regular off the vertex.
\end{lemma}
\begin{proof}
We first compute the cohomology of all powers of $L$. Tensor the
splitting of Proposition~\ref{gl:fsplit} with $nL$ and iterate to get
$H^1(X,nL)\hookrightarrow H^1(X,p^e nL)$ for every $n$ and $e$.
For fixed $n>0$, Serre vanishing kills the target for $e\gg0$.
For $n<0$, apply Serre vanishing to its dual
$H^1(X,K_X-p^e nL)$. Rationality handles $n=0$, so
$H^1(X,nL)=0$ for every $n$. Also $H^2(X,nL)$ is dual to
$H^0(X,-C-nL)=0$ for $n\ge0$. We can therefore use Riemann--Roch:
\begin{equation}\label{co:hilbert}
 h^0(X,nL)=1+\tfrac12(nL)\cdot(nL+C)
          =1+\frac{7n^2+3n}{2}\qquad (n\ge0).
\end{equation}
Summing gives the stated Hilbert series. Since $S$ is the full
section ring of the normal surface $X$, it is normal and
$H^0_{\mathfrak m_S}(S)=H^1_{\mathfrak m_S}(S)=0$. The remaining
group below the top has degree-$n$ piece
$[H^2_{\mathfrak m_S}(S)]_n=H^1(X,nL)=0$. Thus $S$ is
Cohen--Macaulay at the vertex \cite[\S\S3.6, 4.4]{BH}, \cite{Wat81}.
We will identify its punctured spectrum below.

To control all Frobenius powers later, we need bounds for the degrees
of both generators and relations. We first generate $S$ in degree one.
Let $Z\subset\mathbb P^2$ be the nine blowup centers. Since
$h^0(X,C)=1$, evaluation of cubics at $Z$ has rank nine. Hence
$H^1(\mathbb P^2,\mathcal I_Z(3))=0$. Together with
$H^2(\mathbb P^2,\mathcal I_Z(2))=0$, this says that $\mathcal I_Z$
is $4$-regular. The Castelnuovo--Mumford multiplication lemma gives
\[
 H^0(\mathbb P^2,\mathcal O(1))\,H^0(\mathbb P^2,\mathcal I_Z(4))
       =H^0(\mathbb P^2,\mathcal I_Z(5)).
\]
Take a section of $2L$. On $C$ it is a sum of products of sections
of $L|_C$, since the plane cubic embedding is normally generated.
Lift the factors to $H^0(X,L)$ and subtract their products. The
difference belongs to $s_CH^0(X,2L-C)$, with $2L-C=5H-\sum E_i$.
The displayed multiplication for quintics writes this difference as
products too: one factor lies in $s_CH^0(X,H)$, the other in $H^0(X,L)$.
For $n\ge2$, use the vanishings
$H^1(X,(n-1)L)=H^2(X,(n-2)L)=0$. The multiplication lemma on $X$
then gives $H^0(nL)H^0(L)=H^0((n+1)L)$
\cite[\S1.8]{Lazarsfeld04}. Thus $S_1$ generates $S$ and
$\dim_k S_1=6$ by \eqref{co:hilbert}.

For the relations, write $S=P/I_S$ with $P$ polynomial in six
degree-one variables. Pick three general linear parameters for $S$.
They are regular on $P$ and $S$; the Koszul complex gives
$\operatorname{Tor}_1=0$ when we reduce $0\to I_S\to P\to S\to0$
modulo the parameters. The Artinian reduction has Hilbert function
$(1,3,3)$, so its defining ideal contains all cubics. Lift its ideal
generators and apply graded Nakayama. Thus $I_S$ is generated in
degrees at most three.

The degree-one charts now identify the punctured spectrum with the
$\mathbf G_m$-bundle of $L^{-1}$ on $X$, so it is regular. To split
Frobenius on $S$, use the splitting of $X$ and the projection formula
in degrees divisible by $p$. Set the map to zero in the other degrees
\cite[\S1.2]{BrionKumar}.
\end{proof}

Thus we can use six plane quartics through $Z$ as generators.
Since $k$ is perfect, $S$ and $R$ are $F$-finite. Flat completion
preserves dimension, embedding dimension, Cohen--Macaulayness and
Frobenius splitting; excellence gives normality after completion.
It also makes the completion map regular. A nonclosed prime of $R$
contracts away from the vertex since $\mathfrak m_SR=\mathfrak m$,
so the puncture of $R$ is regular.

To represent the canonical module by an ideal, use $K_X=-C$ and
multiply its sections by $s_C$. The section-ring formula
\cite{Wat81}, \cite[\S3.6]{BH} gives
\[
 J_S=\bigoplus_{n\ge0}s_C H^0(X,nL-C)\subseteq S,\qquad
 J=J_SR.
\]
Multiplication by $s_C$ embeds $H^0(X,K_X+nL)$ into $S_n$.
For $n<0$ this canonical component is zero.
For $n\ge0$, Lemma~\ref{co:ring} gives
$H^1(X,nL-C)=H^1(X,-nL)^\vee=0$. Restriction to $C$ therefore
identifies $S/J_S$ with the full section ring of $L|_C$.
This is the normal plane cubic cone. Its vertex local ring is
excellent, so $R/J$ is normal too. In particular $J$ is a
height-one prime.

\subsection{A tight-closure witness in a finite module}

Put $E_S=H^3_{\mathfrak m_S}(J_S)$. By graded local duality this is
$S^\vee$, where $[S^\vee]_n=\operatorname{Hom}_k(S_{-n},k)$.
Its degree-zero part is the one-dimensional socle; pick a generator
$\eta$. After localization and completion, $E_S$ identifies with
the injective hull $E_R$ of $k$ over $R$. We keep the notation $\eta$
for the resulting socle generator.

\begin{proposition}\label{co:witness}
Let $N=(E_S)_{\ge-5}$. It is a submodule of length $221$. For every
$0\ne h\in S_1$ and every $q=p^e$,
\[
 h\eta^{[q]}=0\quad\text{in }F^e_S(N).
\]
In particular $\eta\in 0_{E_R}^{*\mathrm{fg}}$.
\end{proposition}
\begin{proof}
We first kill $h\eta^{[q]}$ in the whole injective hull, where we
can compute by cohomology on $X$. Give $F^e_S(E_S)$ the grading
$\deg(u\otimes v)=\deg u+q\deg v$. Lemma~\ref{pre:top-cech}
identifies it with the top local cohomology of $F^e_S(J_S)$.
We may replace this coefficient module by $J_S^{(q)}$. Indeed,
multiplication gives $F^e_S(J_S)\twoheadrightarrow J_S^{[q]}$
followed by $J_S^{[q]}\subseteq J_S^{(q)}$.
Both maps are isomorphisms at height one because $J_S$ is locally
principal. Their kernels and cokernels have dimension at most one,
so their second and third local cohomology vanish. In degree one,
\[
 [H^3_{\mathfrak m_S}(J_S^{(q)})]_1
    =H^2(X,L-qC)
    =H^0(X,(q-1)C-L)^\vee=0.
\]
The last vanishing follows from $((q-1)C-L)\cdot C=-3$ and nefness
of $C$. Now $h\eta^{[q]}$ has degree one, so it is zero in $F^e_S(E_S)$.

To find one truncation for all $q$, we bound the degrees in a right
module presentation of Frobenius. Give $P=k[T_1,\ldots,T_6]$ the
right action $v\cdot r=vr^q$. Since $k$ is perfect, the monomials
$T^{\boldsymbol\nu}$ with $0\le\nu_i<q$ form a right $P$-basis.
Their ordinary degrees are at most $6(q-1)$. Tensor on the right
with $S$ to get $P/I_S^{[q]}$, free on the same monomials.

We must quotient further by $I_S/I_S^{[q]}$ to present $S$ itself.
Choose generators $f$ of $I_S$ in degrees at most three, as in
Lemma~\ref{co:ring}. Expand the coefficient of each polynomial
multiple of $f$ in the monomial basis over $P^q$. It follows that
the $T^{\boldsymbol\nu}f$ generate the extra right $S$-module
relations. Thus the generator degrees are at most $6(q-1)$ and
the relation degrees at most $6(q-1)+3=6q-3$.

Now tensor the presentation with $E_S$ and take degree one.
A shift $b$ uses $(E_S)_{(1-b)/q}$, with zero contribution when
$(1-b)/q$ is not an integer. Our bounds give $(1-b)/q>-6$ for
every generator and relation. Thus both sides of the presentation
use only pieces in $N=(E_S)_{\ge-5}$, and their map is unchanged
when we replace $E_S$ by $N$. Hence
\[
 [F^e_S(N)]_1\xrightarrow{\ \sim\ }[F^e_S(E_S)]_1
\]
for every $e$. The relation already proved in $E_S$ therefore holds
in $N$, with the same $h$ for all $q$. Formula~\eqref{co:hilbert} gives
\[
 \ell(N)=\sum_{j=0}^5\dim_k S_j=1+6+18+37+63+96=221.
\]
Since $N$ and $F^e_S(N)$ have finite length at the vertex, we may
localize and complete. Tensor Frobenius commutes with this base
change, giving the required relation in $F^e_R(N)$.
\end{proof}

The first cohomology calculation alone puts $\eta$ in big tight
closure. The presentation is needed for finitistic tight closure:
it lets us choose $N$ before $e$ varies. See Lyubeznik--Smith
\cite{LS99,LS01} for the general graded comparisons.

\begin{corollary}\label{co:tests}
The ring $R$ is not weakly $F$-regular, and
$\tau_b(R)=\tau_{\mathrm{fg}}(R)=\mathfrak m$.
\end{corollary}
\begin{proof}
Proposition~\ref{co:witness} puts the nonzero socle element $\eta$
in finitistic tight closure. Since its annihilator is $\mathfrak m$,
we get $\tau_{\mathrm{fg}}(R)\subseteq\mathfrak m$ and failure
of weak $F$-regularity. The big test ideal is nonzero and uniformly
Frobenius-compatible \cite[\S\S3,5]{ST}. Frobenius splitting makes
it radical: if it contains $r^{p^e}$, a splitting applied to
$F^e_*r^{p^e}$ puts $r$ in the ideal. On the regular puncture
the big test ideal is the unit ideal. Consequently,
$\tau_b(R)\subseteq\tau_{\mathrm{fg}}(R)\subseteq\mathfrak m$
gives both equalities.
\end{proof}

\begin{proposition}\label{co:ideal}
There are linear forms $x_1,y_2,y_3,w\in S_1$ with $x_1\in J_S$
having the following properties. Set
\[
 I=(x_1^5 J,y_2^6,y_3^6)R,\qquad u=(x_1y_2y_3)^5w^2
\]
and $K=I+(u)$. Then $u\in I^*\setminus I$. The ideals $I\subsetneq K$
are $\mathfrak m$-primary and have colengths $1368$ and $1367$,
respectively. Also $e_{\mathrm{HK}}(I)-e_{\mathrm{HK}}(K)=0=s(R)$.
\end{proposition}
\begin{proof}
We choose the parameters so that the socle is visible on the cubic
cone. Pick two plane lines meeting off the cubic. Their forms give
parameters $y_2,y_3$ on $S/J_S$; complete them to a basis of
$(S/J_S)_1$ with $w$. Modulo these parameters the cubic equation
is a nonzero multiple of $w^3$, so the quotient is $k[w]/(w^3)$.
General lifts of $y_2,y_3$ extend to parameters in $S$ as well.

We need the third parameter in $(J_S)_1=s_CH^0(H)$.
Since $H$ is globally generated, these sections have common zero
locus $C$ on $X$, and their ideal in $S$ has radical $J_S$.
No minimal prime of $(y_2,y_3)$ contains $J_S$: the ideal
$J_S+(y_2,y_3)$ cuts out the vertex. The field $k$ is infinite,
so we can choose $x_1\in(J_S)_1$ outside these minimal primes.
This makes $x_1,y_2,y_3$ parameters.

For $n\ge1$ set
\[
 I_n=(x_1^{n-1}J,y_2^n,y_3^n)R,\qquad
 u_n=(x_1y_2y_3)^{n-1}w^2.
\]
We will show that $u_n$ generates the socle of $R/I_n$.
The ideal $x_1^{n-1}J\simeq J$ is canonical, and its quotient is
two-dimensional Gorenstein. Indeed, the canonical ideal sequence
gives depth two. Applying $\operatorname{Hom}_R(-,J)$ and using
$\operatorname{End}_R(J)=R$ identifies the canonical module of
the quotient with the quotient itself. Now $y_2,y_3$ cut out the
vertex on both $V(J)$ and $V(x_1)$. Thus they are parameters
modulo $x_1^{n-1}J$, and $R/I_n$ is Artinian Gorenstein.
To follow its socle as $n$ increases, we use
\[
 (I_{n+1}:x_1y_2y_3)=I_n.
\]
Modulo $x_1^nJ$, the elements $y_2,y_3$ form a regular sequence.
Taking the colon by $y_2y_3$ therefore drops their exponents from
$n+1$ to $n$. Modulo $(y_2^n,y_3^n)$, the element $x_1$ is regular,
so the colon by $x_1$ changes $x_1^nJ$ to $x_1^{n-1}J$.
This proves the equality and gives an injection
$R/I_n\to R/I_{n+1}$ by multiplication by $x_1y_2y_3$.
The socle $kw^2$ of $R/I_1$ consequently maps to the nonzero
socle $ku_n$ of $R/I_n$.

To include the module $N$ of Proposition~\ref{co:witness}, take
$n=6$. The Artinian Gorenstein ring $R/I_6$ is its own Matlis
dual, so it embeds in $E_R$ with image $\operatorname{Ann}_{E_R}(I_6)$.
Since $I_6\subseteq\mathfrak m^6$, this image contains
$\operatorname{Ann}_{E_R}(\mathfrak m^6)=N$; the last equality
is the dual of $S/\mathfrak m_S^6$. The socle $ku_6$ maps to $k\eta$.
Tensor $N\hookrightarrow R/I_6$ with Frobenius. The proposition
gives $hu_6^q=0$ in $F^e_R(R/I_6)=R/I_6^{[q]}$ for every $q$,
so $u_6\in I_6^*\setminus I_6$.

We can compute the colength before completion. Subtracting the
Hilbert series of the cubic hypersurface $S/J_S$ from that of $S$ gives
\[
 \operatorname{Hilb}_{J_S}(z)=\frac{3z+3z^2+z^3}{(1-z)^3}.
\]
Multiplication by $x_1^{n-1}$ shifts $J_S$ by $n-1$ degrees.
The powers $y_2^n,y_3^n$ are regular on its quotient. Thus the
graded quotient defining $R/I_n$ has series
\[
 (1-z^n)^2
 \left(\operatorname{Hilb}_{S}(z)
    -z^{n-1}\operatorname{Hilb}_{J_S}(z)\right).
\]
The two numerators have equal value at $1$. The derivative of their
difference there is $9-12-7(n-1)=4-7n$. Hence the displayed
polynomial has degree $3n-1$ and value $n^2(7n-4)$ at $1$.
For $n=6$, the socle degree is $17$ and the length is $1368$.
Quotienting further by $u$ kills only the one-dimensional socle,
so $R/K$ has length $1367$.

For the Hilbert--Kunz difference, fix $q=p^e$ and put
$B_q=(I^{[q]}:u^q)$. The same nonzero $h$ lies in every $B_q$
by Proposition~\ref{co:witness}. To bound the colength, we need
one constant for all $q$. Choose $d$ with $\mathfrak m^d\subset I$
and set $c=d+6$. Every monomial of degree $(d+6)q$ in the six
generators is divisible by the $q$th power of a degree-$d$ monomial.
Thus $\mathfrak m^{cq}\subset I^{[q]}$, and
\[
 \ell_R(K^{[q]}/I^{[q]})=\ell_R(R/B_q)
       \le \ell_R(R/(h,\mathfrak m^{cq}))=O(q^2).
\]
Here the $O(q^2)$ bound comes from Hilbert--Samuel growth on the
two-dimensional ring $R/(h)$. Dividing by $q^3$ proves
$e_{\mathrm{HK}}(I)=e_{\mathrm{HK}}(K)$. Since $R$ fails weak
$F$-regularity, it also fails strong $F$-regularity. The positivity
criterion then gives $s(R)=0$ \cite{AL03,BST12}.
\end{proof}

\subsection{Incidence and connectedness on finite extensions}

A finite extension of $R$ need not be graded, so we cannot apply
Lemma~\ref{gl:connected} directly to a cover of $X$. Instead, blow
up $\mathfrak m$ and write $g:V\to\Spec R$. We will use $X$ in
the exceptional fiber.

Before localization and completion, the blowup is the total space
of $L^{-1}$. On a degree-one chart with frame $s$, we adjoin ratios
$t/s$ of linear generators. They generate the affine chart of $X$,
with $s$ as fiber coordinate. Blowup commutes with flat base change;
the localization and completion maps are regular, so $V$ is regular.
Write $X_0\cong X$ for the exceptional surface and $C_V$ for the
pullback of $C$ along $V\to X$. Then
\begin{equation}\label{co:blowup}
 \mathfrak m\mathcal O_V=\mathcal O_V(-X_0),\quad
 J\mathcal O_V=\mathcal O_V(-X_0-C_V),\quad
 \mathcal O_V(X_0)|_{X_0}=L^{-1}.
\end{equation}
For the middle equality, write a degree-$n$ section of $J_S$ on
a line-bundle chart. It contains the $n$th power of the fiber
coordinate and vanishes along $C$. In degree one, remove the zero
section and $C_V$. The remaining sections generate everywhere since
$L-C=H$ is globally generated. This proves the equality before,
and hence after, flat base change. Off $X_0$, the divisor $C_V$
is the punctured prime divisor $V(J)$. Since $X_0$ is not one of
its components, $C_V$ is prime as well.

Fix a finite extension of normal domains $R\subset B$. As a finite
algebra over $R$, the ring $B$ is a product of complete local rings.
It is a domain, so there is only one factor. Write $\mathfrak n_B$
for its maximal ideal; the residue field is $k$ since $k$ is
algebraically closed. Set
\[
 U_B=\Spec B\setminus\{\mathfrak n_B\},\qquad
 D_B^\circ=\Spec (B/JB)\setminus\{\mathfrak n_B\}.
\]
Later we will compare sections of a torsor on $D_B^\circ$.
Connectedness will make their difference one constant. We also need
every prime divisor of $B$ to meet $D_B^\circ$, where we can
evaluate the inertia action on those sections.

\begin{lemma}\label{co:incidence}
If $P\ne J$ is a height-one prime of $R$, then $V(P)\cap V(J)$
contains a point different from $\mathfrak m$. In particular every
prime divisor of $\Spec B$ meets $D_B^\circ$.
\end{lemma}
\begin{proof}
Suppose $V(P)\cap V(J)$ is supported at the vertex. We will use
negative definiteness on a surface over $V(P)$. Normalize the strict
transform of $V(P)$ in $V$ and resolve it. This excellent surface
has a resolution $Z$ proper birational over the normalization of $V(P)$.
Let $A$ be the pullback of $C_V$ to $Z$. Since the generic point
of $V(P)$ is outside $V(J)$, the divisor $A$ is effective.
Our assumption makes it exceptional. But its line bundle comes
from the nef divisor $C$ on $X$, so $A\cdot T\ge0$ for every
exceptional curve $T$ and hence $A^2\ge0$. Negative definiteness
of the exceptional intersection matrix forces $A=0$
\cite{Mumford61,Lipman}.

We now show that $A$ cannot be zero. From the graph of the restricted
generators, the strict transform of $V(P)$ is the blowup of its
maximal ideal. The exceptional fiber is the Proj of the associated
graded ring of the two-dimensional local domain $R/P$, so it is
one-dimensional. Pick a proper curve in $Z$ mapping onto a curve
$T_0$ in $X_0$. If $T_0=C$, our curve lies in the support of $A$.
Otherwise $T_0$ meets $C$, again giving nonempty support for $A$.
Both cases contradict $A=0$.

For a prime divisor of $B$, finiteness and going down give a
height-one contraction in $R$, and the divisor maps onto it.
If the contraction is $J$, its generic point already lies in
$D_B^\circ$. Otherwise the intersection just proved supplies a
point off the vertex, which lifts to the divisor in $\Spec B$.
\end{proof}

\begin{proposition}\label{co:connected}
The punctured divisor $D_B^\circ$ is connected for every finite
extension of normal domains $R\subset B$.
\end{proposition}
\begin{proof}
Normalize $V$ in $\operatorname{Frac}(B)$ and write $f:Y\to V$.
Excellence makes $f$ finite. The map $Y\to\Spec B$ is proper
birational and an isomorphism over $U_B$. Set
\[
 E=f^*X_0,\qquad D=f^*C_V .
\]
The support of $E$ is the closed fiber over $\mathfrak n_B$.
It is connected by normality of $B$ and proper birationality.
Every prime component of $E$ maps finitely onto $X$. Thus, for
an integral curve $T$ in this fiber, \eqref{co:blowup} gives
\begin{equation}\label{co:negE}
 E\cdot T=-[k(T):k(f(T))]\,L\cdot f(T)<0.
\end{equation}
Off $E$, the support of $D$ is $D_B^\circ$. Suppose it has
$s>1$ connected components. Take their closures with the
multiplicities from $D$, giving Weil divisors $D_1,\ldots,D_s$.
Every prime component of $D$ dominates $C_V$ under the finite map
$f$, so $\sum_iD_i=D$. Each $D_i$ is Cartier off $E$, and distinct
$D_i$ can meet only in $E$.

We will first show that distinct $D_i$ cannot meet along a curve.
Their intersections with $E$ should have negative degree by
\eqref{co:negE}, but the $D_i$ need not be Cartier. Choose a
projective resolution $\pi:Z\to Y$, which exists for this
quasi-excellent threefold
\cite[Corollary 1.2 and Proposition 4.4]{CP}. We will add
exceptional surfaces to the strict transforms and obtain rational
divisors $A_i$ whose intersections we can compute.

For a triple product with $\pi^*E$, intersect the other divisors
on each surface component of $\pi^*E$. Sum the degrees with the
multiplicities of these components. The degrees are defined because
the support of $\pi^*E$ is proper.

Write $D_i'$ for the strict transform. For an exceptional surface
whose center is a curve $T$, localize at the generic point of $T$.
We get a resolution of the normal surface $\Spec\mathcal O_{Y,T}$.
Let $M=(E_a\cdot E_b)$ be its exceptional intersection matrix.
We choose $c_a$ so that the corrected divisor is orthogonal to
every exceptional curve:
\[
 \left(D_i'+\sum_a c_aE_a\right)\cdot E_b=0\quad\text{for all }b.
\]
Negative definiteness of $M$ gives unique coefficients $c_a$.
For later mixed intersections, we also need $c_a\ge0$.
The matrix $-M$ is positive definite with nonpositive off-diagonal
entries. Write $-M=tI-N$ with $N$ nonnegative and $t$ larger than
its spectral radius. Then $(-M)^{-1}=\sum_{n\ge0}t^{-n-1}N^n$
has nonnegative entries, strictly positive within each connected block.
Since $D_i'$ meets the exceptional curves nonnegatively, this gives
$c_a\ge0$. Use these coefficients on the corresponding exceptional
surfaces of $Z$, for every curve center. Set the coefficients over
point centers to zero for now, and call the resulting divisor $A_i^0$.

It remains to correct along the exceptional surfaces
$F_1,\ldots,F_r$ with point centers. We use an effective sufficiently
ample relative hyperplane $H_Z$ on $Z$ over $\Spec B$.
Choose $H_Z$ to contain no exceptional surface and no curve common
to two exceptional surfaces. There are finitely many conditions,
so a relatively very ample system over the infinite residue field
allows this choice. The matrix
\[
 M^0_{ab}=H_Z\cdot F_a\cdot F_b
\]
is negative definite. To see this, normalize and resolve each
integral surface component of $H_Z$. It maps properly birationally
to the normalization of its image in $Y$. Restriction and pullback
send the $F_a$ to effective exceptional curve divisors, on which
the surface intersection form is negative definite.

No nonzero combination of the $F_a$ restricts to zero on all these
surfaces. Indeed, choose $F_a$ with nonzero coefficient.
The ample restriction $H_Z|_{F_a}$ cuts a curve whose generic point
lies on no other $F_b$, by our choice of $H_Z$.
Its strict transform retains the nonzero coefficient on a resolved
component. Summing the surface forms therefore gives a negative
definite matrix $M^0$. We can now choose unique rational numbers
$b_{ia}$ with
\[
 A_i=A_i^0+\sum_a b_{ia}F_a,\qquad A_i H_Z F_a=0\quad(1\le a\le r).
\]
The new surfaces do not change the equations at generic curve
centers, so $A_i$ satisfies both sets of equations. The ordinary
pullback $\pi^*D$ does too: it has degree zero on every contracted
curve, and on each localized resolution it is the pullback of the
Cartier divisor $D$. The corrections are linear and unique. Hence
\begin{equation}\label{co:sumA}
 \sum_i A_i=\pi^*D.
\end{equation}
We do not need a sign for $b_{ia}$.

We next show $A_i^2\pi^*E\le0$ using Hodge index on each surface
in $\pi^*E$. The projection formula allows us to normalize and
resolve these surfaces. On the strict transform of a component of
$E$, the pullback of $C$ is nonzero and nef with square zero,
since this surface maps generically finitely onto $X$.
Every curve in $A_i$ restricted to this surface maps into $C$ or
to a point of $X$. Indeed, $D_i'$ lies over $C_V$, and a curve
center has a nonzero correction only if it lies in $D_i$.
Since $C^2=0$, the restriction of $A_i$ is orthogonal to the
pullback of $C$. Hodge index makes its square nonpositive.

On a surface mapping onto a curve in $Y$, normalize the base curve
and take Stein factorization. Its fiber class is nonzero and nef
with square zero. Our equations at the generic curve center give
degree zero for $A_i$ on the fiber, so Hodge index again applies.
On a surface $F_a$ over a point, use $A_iH_ZF_a=0$ and ampleness
of $H_Z|_{F_a}$. Every surface thus contributes a nonpositive
number:
\begin{equation}\label{co:self}
 A_i^2\pi^*E\le0 .
\end{equation}

For $i\ne j$, we need the sign of the mixed intersection.
We claim that $\pi_*(A_iA_j)$ is an effective rational sum of the
curves common to $D_i,D_j$, with positive coefficient at each one.
In computing this pushforward, we can replace $A_j$ by $D_j'$.
A surface of $A_j-D_j'$ over a point contributes zero as a
one-cycle. A surface over a curve contributes the degree of $A_i$
on the generic fiber, which is zero by our equations.

The intersections of $D_j'$ with $D_i'$ and with the corrections
over curves are proper and effective, since $c_a\ge0$.
The terms over points still push forward to zero. At the generic
point of a common curve, compute on the normal local surface
\cite{Mumford61}. If the strict transforms meet, they have positive
intersection. If they do not, both meet the connected exceptional
fiber over the closed point. Strict positivity of $-M^{-1}$ on
this connected block again gives a positive numerical intersection.
This proves the claim. Every common curve lies in $E$, where its
degree against $E$ is negative by \eqref{co:negE}. By projection,
\begin{equation}\label{co:mixed}
 A_i A_j\pi^*E\le0,
 \qquad\text{with strict inequality if $D_i,D_j$ meet along a curve.}
\end{equation}

The sum of these nonpositive intersections is zero. Indeed, push
down first to $Y$ and then to $V$:
\[
 A_i\pi^*D\pi^*E=D_i D E
      =(f_*D_i) C_V X_0=0.
\]
Here $f_*D_i$ is a multiple of $C_V$, and
$C_V^2X_0=C^2=0$ on $X_0$. Substitute \eqref{co:sumA} to get
\[
 0=A_i^2\pi^*E+\sum_{j\ne i} A_iA_j\pi^*E.
\]
By \eqref{co:self} and \eqref{co:mixed}, every term is nonpositive,
so every term is zero. The strict inequality in \eqref{co:mixed}
therefore rules out a curve common to distinct $D_i$.

We must also rule out isolated intersections. If two $D_i$ meet
at an isolated point, complete the local ring of $Y$ there.
It is a complete normal local domain of dimension three, and $D$
is principal. Since a principal ideal has cohomological dimension
at most one, Grothendieck connectedness makes its punctured divisor
connected
\cite[Theorem~1.6]{Varbaro09}, \cite[Tag 0ECR]{Stacks}. But the
parts through the point still have positive-dimensional support
after completion and meet only at the closed point. Removing that
point disconnects them, a contradiction. Thus the $D_i$ are disjoint
on all of $Y$.

We can now use connectedness on covers of $X$. Join two components
of $E$ when they share a curve. This graph is connected: otherwise,
connectedness of $E$ would give isolated intersections between two
groups of components. The same principal-divisor argument, applied
to $E$, rules this out.

Normalize a component of $E$. It maps finitely onto $X$, so the
inverse image of $C$ is nonempty and connected by
Lemma~\ref{gl:connected}. Hence this component meets exactly one
$D_i$. A curve shared by two components maps finitely onto a curve
in $X$. Its image is $C$ or meets $C$ by Lemma~\ref{gl:strict},
so these components meet the same $D_i$. Following the graph shows
that all components meet one $D_i$. But every $D_i$ meets the
closed fiber by properness over the local base. Thus $s=1$, proving
the connectedness of $D_B^\circ$.
\end{proof}

\subsection{A class which survives every finite cover}

To prove splitting, we return to the elliptic class on $C$.
Since $C$ is ordinary and $k$ is algebraically closed, we can pick
$0\ne\alpha\in H^1(C,\mathcal O_C)$ with $F\alpha=\alpha$.
Pull the corresponding nontrivial Artin--Schreier $\mathbb F_p$-torsor
back to the punctured cubic cone, and then to $D_R^\circ$.
Call this torsor $\mathcal P$ and its coherent class $\alpha$.
On the graded cone, the class lies in degree zero of
$H^2_{\mathfrak m_S}(S/J_S)$. Localization at the vertex and
faithfully flat completion preserve its nonvanishing.

The boundary for $0\to J\to R\to R/J\to0$ sends $\alpha$ to a
socle generator $\eta$ of $H^3_{\mathfrak m}(J)=E_R$.
Indeed, before completion its degree-zero part is
\[
 H^1(C,\mathcal O_C)\longrightarrow H^2(X,\mathcal O_X(-C)),
\]
which is an isomorphism since $H^1(X,\mathcal O_X)=H^2(X,\mathcal O_X)=0$.
The torsor $\mathcal P$ is nontrivial even over
$\operatorname{Frac}(R/J)$. Otherwise, finiteness and normality
would extend its generic section to $D_R^\circ$. This would kill
the coherent class $\alpha$, contradicting its nonvanishing after
completion.

\begin{proposition}\label{co:splinter}
Every finite extension of $R$ splits as an $R$-module map.
\end{proposition}
\begin{proof}
For a finite $R$-algebra $B$, we must show that
$1\otimes\eta\ne0$ in $B\otimes_R E_R$ by
Lemma~\ref{pre:socle-splitting}. Indeed, the dual map is evaluation
at $1$,
\[
 \operatorname{Hom}_R(B,R)\longrightarrow R .
\]
and a functional mapping to $1$ is the retraction we need.

First suppose $B$ is normal and generically separable over $R$.
If $1\otimes\eta=0$, we will lift $\alpha$ from $D_B^\circ$ to
$U_B$. Lemma~\ref{pre:top-cech} gives
\[
 B\otimes_R H^3_{\mathfrak m}(J)
     \simeq H^3_{\mathfrak n_B}(JB).
\]
The lemma initially gives coefficients $B\otimes_R J$.
We may replace this module by $JB$: the surjection has finite-length
kernel because $J$ is invertible off the closed point, with a
nonzerodivisor as local generator in $B$. It therefore induces an
isomorphism on top cohomology. Since $\eta$ is the boundary of
$\alpha$, the vanishing of $1\otimes\eta$ now lifts the pullback
of $\alpha$ to
$\beta\in H^2_{\mathfrak n_B}(B)=H^1(U_B,\mathcal O_{U_B})$.

To obtain a torsor, we need the lift to satisfy $F\beta=\beta$.
The normal three-dimensional ring $B$ is Cohen--Macaulay on its
puncture. Present $B$ as a quotient of a complete regular local
ring and apply local duality. The dual of $H^2_{\mathfrak n_B}(B)$
is a finite deficiency module. Equidimensionality and
Cohen--Macaulayness make it zero away from the closed point.
Thus the dual and $H^2_{\mathfrak n_B}(B)$ have finite length,
and the latter is finite-dimensional over $k$.

Let $W$ be the kernel of restriction to
$H^1(D_B^\circ,\mathcal O)$. It is Frobenius-stable and contains
$F\beta-\beta$, since $F\alpha=\alpha$.
Lemma~\ref{pre:as-surjectivity}(i) gives $w\in W$ with
$F\beta-\beta=Fw-w$. Replace $\beta$ by $\beta-w$.
This keeps its restriction and makes $F\beta=\beta$.
Artin--Schreier on $U_B$ now gives a finite \'etale
$\mathbb F_p$-torsor killing $\beta$.

We pass to a Galois cover where the coherent class of $\mathcal P$
vanishes. Pick a connected component of the torsor just obtained
and take the Galois closure of its function field over
$\operatorname{Frac}(R)$. Normalize $R$ in this field to get $A$,
finite by excellence, and write $G$ for the Galois group.
The coherent class vanishes on $D_A^\circ$. To obtain a section
of $\mathcal P$ itself, we still need $F-1$ onto on
$\Gamma(D_A^\circ,\mathcal O)$.

Put $B'=A/JA$. Off the closed point this quotient is cut out by
a Cartier divisor. Each component dominates $V(J)$ by going down
and contains the closed point in its closure. Hence $B'$ is
equidimensional of dimension two. At a nonclosed point, it is the
quotient of a normal local ring of dimension at most two by a
nonzerodivisor, so it is Cohen--Macaulay. The local duality argument
used for $B$ gives finite length of $H^1_{\mathfrak n_A}(B')$.
The sequence
\[
 0\longrightarrow H^0_{\mathfrak n_A}(B')\longrightarrow B'
 \longrightarrow \Gamma(D_A^\circ,\mathcal O)
 \longrightarrow H^1_{\mathfrak n_A}(B')\longrightarrow0
\]
therefore makes $\Gamma(D_A^\circ,\mathcal O)$ finite over the
complete local ring $B'$, whose residue field is $k$.
Lemma~\ref{pre:as-surjectivity}(ii) makes $F-1$ onto on this
finite algebra, even if $B'$ has nilpotents. Artin--Schreier now
embeds $H^1_{\mathrm{\acute{e}t}}(D_A^\circ,\mathbb F_p)$ into
$H^1(D_A^\circ,\mathcal O)$. Since the coherent class is zero,
$\mathcal P$ has a section on $D_A^\circ$.

Fix a section $s$. For $\sigma\in G$, connectedness of $D_A^\circ$
from Proposition~\ref{co:connected} makes $\sigma s-s$ a single
constant $\lambda(\sigma)\in\mathbb F_p$. The action on constants
is trivial, so we get a character $\lambda:G\to\mathbb F_p$.
We will use it to construct a nontrivial torsor on $U_R$.
First we must show that $\lambda\ne0$. At the generic point of
$J$, the residue extensions may be inseparable even though
$\operatorname{Frac}(A)/\operatorname{Frac}(R)$ is separable.

Take the integral closure of the DVR $R_J$ in $\operatorname{Frac}(A)$
and reduce modulo the radical of its extended maximal ideal.
Call the quotient $T$. The integral closure is semilocal, so $T$
is the product of the residue fields at primes over $J$.
The group $G$ permutes these factors transitively. We claim that
$T^G$ is purely inseparable over $\kappa(J)$.
Lift an invariant $b\in T$ to the semilocal ring. Its orbit
polynomial has coefficients in $R_J$ and reduces to $(Z-b)^{|G|}$.
Write $|G|=p^am$ with $p\nmid m$. The coefficient of
$Z^{|G|-p^a}$ gives $b^{p^a}\in\kappa(J)$, proving the claim.

If $\lambda=0$, the section over $T$ is $G$-invariant and maps
the coordinate field of the generic torsor $\mathcal P$ into $T^G$.
This is a separable field of degree $p$ over $\kappa(J)$:
the generic torsor is nontrivial, and a nontrivial torsor of prime
order over a field is connected. It cannot lie in a purely
inseparable extension. Thus $\lambda\ne0$, giving a quotient of
$G$ of order $p$.

To remove ramification, let $\sigma$ lie in the inertia group of
a prime divisor of $A$ over $R$. It fixes the residue field at the
generic point, so it acts identically on the reduced divisor.
By Lemma~\ref{co:incidence}, choose a point of this divisor in
$D_A^\circ$. At a geometric point above it, $s$ and $\sigma s$
have equal values. Thus $\lambda(\sigma)=0$ for every divisorial
inertia group. The normalization in the fixed field of
$\ker\lambda$ is consequently \'etale in codimension one.
Indeed, after strict henselization of a height-one DVR, the local
Galois group is the inertia group; this includes any inseparable
residue contribution.

Purity of the branch locus on the regular puncture $U_R$ now gives
a nontrivial \'etale $\mathbb F_p$-torsor
\cite[Tag 0BMB]{Stacks}. But normality gives
$\Gamma(U_R,\mathcal O)=R$, and Cohen--Macaulayness gives
$H^1(U_R,\mathcal O)=H^2_{\mathfrak m}(R)=0$.
Also $(F-1)R=R$ by Lemma~\ref{pre:as-surjectivity}(ii).
Artin--Schreier then gives
$H^1_{\mathrm{\acute{e}t}}(U_R,\mathbb F_p)=0$, a contradiction.
This proves splitting for finite normal generically separable
extensions.

It remains to allow inseparable extensions. Given a finite domain
extension, pass to its normalization and let $B_s$ be the normalization
in its maximal separable subfield. Choose $q=p^e$ so that every
$q$th power in the extension belongs to $B_s$. The extension is
then a subring of $B_s^{1/q}$. Taking $q$th roots of the retraction
$B_s\to R$ gives an $R^{1/q}$-linear retraction
$B_s^{1/q}\to R^{1/q}$. Compose with the Frobenius retraction
$R^{1/q}\to R$ and restrict to the given extension.
For a finite surjective $R$-algebra, take a prime over zero and
compose the quotient map with the retraction of the resulting domain.
\end{proof}

For the ideal of Proposition~\ref{co:ideal}, splitting now gives
\[
 I^F=I^+=I\subsetneq I^* .
\]
Indeed, a split extension contracts the extended ideal to $I$.
Frobenius splitting gives $I^F=I$, while
Proposition~\ref{co:splinter} gives $I^+=I$. Smith's theorem
identifies plus and tight closure for parameter ideals
\cite{Smith94}, so this $I$ cannot be a parameter ideal.

\subsection{The discrepancy over the vertex}

To rule out klt type, we use the same exceptional surface for every
boundary. Fix an effective rational Weil divisor $\Delta$ on
$\Spec R$ with $K_R+\Delta$ rational Cartier. On the regular
blowup $g:V\to\Spec R$, write
\[
 K_V+\Delta_V=g^*(K_R+\Delta)+aX_0,
\]
where $\Delta_V$ is the strict transform, $X_0$ is the only
exceptional prime, and $a$ is its discrepancy. A Cartier multiple
of $K_R+\Delta$ is principal on $\Spec R$, so its pullback is
numerically trivial on $X_0$. The restriction
$\Delta_X=\Delta_V|_{X_0}$ is effective since $X_0$ is not a
component of $\Delta_V$. Adjunction and \eqref{co:blowup} now give
\[
 K_X+\Delta_X\equiv -(a+1)L .
\]
Intersect with the nef curve $C$. Since $K_X\cdot C=0$, we get
$0\le\Delta_X\cdot C=-3(a+1)$, hence $a\le-1$.
No effective boundary can therefore make the pair klt, which requires
$a>-1$ \cite[\S2.3]{KM}. This proves the last assertion of
Theorem~\ref{thm:local}; Lemma~\ref{co:ring},
Corollary~\ref{co:tests} and Proposition~\ref{co:splinter} give
its other assertions.

Corollary~5.9 of \cite{CEMS} assumes that the anticanonical algebra
is finitely generated. We can see its failure here by retaining the
internal degree of a section, in addition to its reflexive degree.
The sections of internal degree zero cannot generate those of
internal degree one from finitely many elements.

\begin{corollary}\label{co:anti}
The anticanonical symbolic algebras of $S$, $S_{\mathfrak m_S}$ and
$R$ are not finitely generated. The same holds for every positive
Veronese with respect to the anticanonical degree.
\end{corollary}
\begin{proof}
Pull $\mathcal O_X(C)$ back to the punctured cone to obtain the
anticanonical divisorial module. Its powers extend reflexively across
the vertex, with bigraded pieces
\[
 \mathcal B_{m,n}=H^0(X,nL+mC),\qquad m\ge0,\quad n\in\mathbb Z .
\]
If $n<0$, intersection with $C$ shows that the piece is zero.
For $n=0$, the pieces form $k[s_C]$ since $h^0(X,mC)=1$.
To compute internal degree one, start from $h^0(X,H)=3$ and
$H^1(X,H)=0$. For $b\ge1$, the restriction of $H+bC$ to $C$
has degree three. Induction along the restriction sequences gives
$H^1(X,H+bC)=0$ and $h^0(X,L+mC)=6+3m$.

We want the same obstruction after completion, so pass to the closed
fiber $\mathcal T=\mathcal B/\mathfrak m_S\mathcal B$.
Both gradings descend, and internal degree zero remains $k[s_C]$.
At reflexive degree $m$, the part removed from internal degree one
is exactly $s_C^mH^0(X,L)$. Hence
\[
 \dim_k\mathcal T_{m,1}=3m.
\]
If $\mathcal T$ were finitely generated, choose bihomogeneous
generators. All internal degrees are nonnegative, so a monomial of
internal degree one uses exactly one degree-one generator.
The other factors lie in $k[s_C]$. Thus $\mathcal T_{*,1}$ would
be finite over $k[s_C]$, with bounded dimensions in the anticanonical
grading. This contradicts growth as $3m$. For a Veronese of index
$d$, use $k[s_C^d]$ instead; the dimensions are $3dm$ and remain
unbounded.

Finally, localization at the vertex and completion preserve this
closed fiber algebra. Indeed, flat base change for finite Hom
modules commutes with the duals defining the reflexive powers
\cite[Tag 087R]{Stacks}. Apply it to the finite divisorial modules
and their powers. Finite generation over the local or complete ring
would then make the closed fiber algebra finitely generated over $k$, contrary
to what we just proved.
\end{proof}

\section{Two test ideals in characteristic two}\label{tc:section}

We prove Theorem~\ref{thm:gap} in characteristic two by following a
cohomology class through Frobenius. At a fixed \v Cech stage, its
denominator $t^N$ becomes $t^{Nq}$. We will produce torsion classes
requiring more than $Nq$ powers of $t$, for every fixed $N$. In the
injective hull we instead pass from relative cohomology $M$ to
$H^1_{(t)}(M)=M_t/\operatorname{im}(M)$, where this torsion dies.

Take a section ring over $\mathbf F_2[[t]]$ and complete at the closed
vertex to get $R$. The principal part of Section~\ref{tc:principal}
will give one element of its injective hull $E_R$ whose multiples
detect all these torsion classes. This separates the two closures for
$(R,J^{10/3})$. A cubic cover will then give the ordinary test ideals.

\subsection{The bundle on a genus-two curve}\label{tc:bundle}
Set $k=\mathbf F_2$, $A_0=k[[t]]$, and $K=k((t))$. Let $C$ be the
smooth projective model of $y^2+y=x^5$. Write $P$ for its point at
infinity and put $B=\mathcal O_C(P)$. Take the charts
\[
 U=\operatorname{Spec} k[x,y]/(y^2+y+x^5),\qquad
 V=\operatorname{Spec} k[u,z]/(z^2+u^3z+u),
 \qquad u=x^{-1},\quad z=y/x^3 .
\]
The map $x:C\to\mathbf P^1$ has degree two, with only $(u,z)=(0,0)$
over infinity. There $z$ is a parameter and $u$ has order two, so
$y=x^3z$ has order $-5$. The differential $dx$ has no zero on $U$.
On $V$ the equation $(1+u^2z)du=u^3\,dz$ gives order two at $P$.
Thus $\omega_C=B^2$ and $g(C)=2$.

Set $C_{A_0}=C\times_k\operatorname{Spec}A_0$. On the overlap we have
$w=(y+1)/x^2=z^{-1}$. Define the bundle $\mathcal E$ on $C_{A_0}$ by
\begin{equation}\label{tc:matrix}
 \mathrm{frame}_V=\mathrm{frame}_U\,G_t,\qquad
 G_t=\begin{pmatrix}
 z(1+tx^2+t^2x^3)&x+tx^2\\ tx&w
 \end{pmatrix}.
\end{equation}
Since $zw=1$, the two copies of $tx^2+t^2x^3$ cancel and
$\det G_t=1$. Put $E_*=\mathcal E|_{t=0}$.

\begin{lemma}\label{tc:special}
We have $E_*=F_{C*}B^{-1}$. It is geometrically stable of degree zero.
The counit $c:F_C^*E_*\to B^{-1}$ fits in an exact sequence
\[
 0\longrightarrow B\longrightarrow F_C^*E_*
       \xrightarrow{c} B^{-1}\longrightarrow0 ,
 \qquad F_C^{2*}E_*\simeq B^2\oplus B^{-2}.
\]
Consequently the slopes of every $\operatorname{Sym}^jE_*$ and its dual
lie between $-j/2$ and $j/2$.
\end{lemma}
\begin{proof}
Use $1,x$ as a Frobenius basis on $U$, which is étale over the
$x$-line. On $V$ use $z^2,z+u^3$ in the ideal of $P$. Their
columns in the first basis are $(z,0),(x,w)$, since scalars act by
squaring and $x^2+w^2x=z+u^3$. The determinant is $zw=1$ on the
overlap. At $P$ their orders are two and one, so they span
$\mathfrak m_P/\mathfrak m_P^3$, the fiber of $F_{C*}B^{-1}$.
The transition is therefore $G_0$, as for the destabilized bundle
in \cite[Proposition 5.1]{Duc}.

To check geometric stability, extend constants to an algebraic closure
and pick a line subbundle $M\subset E_*$. Frobenius adjunction gives a nonzero map
from its pullback to $B^{-1}$, hence $2\deg M\le-1$.
The counit is locally multiplication, so it is onto, with kernel $B$
by determinants. Its next pullback splits because $H^1(C,B^4)=0$.
After these two pullbacks, the symmetric power and its dual have line
summands of degrees between $-2j$ and $2j$. Divide the slope bounds
by four to get the asserted bounds before pullback.
\end{proof}

We use $\varphi=F_C\times\mathrm{id}_{A_0}$ to compare the generic
bundles. This curve Frobenius squares $x,y$ and fixes $t$.
For tight closure we need absolute Frobenius, which also squares $t$.
For $q=2^e$, the coefficient change $t\mapsto t^q$ takes
$\varphi^{e*}\mathcal E$ to $F_{\mathrm{abs}}^{e*}\mathcal E$.
It preserves any external twist pulled back from $C$.

\begin{lemma}\label{tc:periodic}
For $\sigma(t)=t/(1+t)$, the generic bundles satisfy
\[
 \varphi^{2*}\mathcal E_K\simeq(\mathcal E_{\sigma(t)})_K,\qquad
 \varphi^{4*}\mathcal E_K\simeq\mathcal E_K .
\]
All symmetric powers of $\mathcal E_K$, their duals, and their curve
Frobenius pullbacks are geometrically semistable of degree zero.
\end{lemma}
\begin{proof}
Section~\ref{tc:comparison-matrix} gives a map
$\mathcal E_{\sigma(t)}\to\varphi^{2*}\mathcal E$ of determinant
$t^2(1+t+t^2+t^7)$, so it is invertible over $K$.
Apply the map twice, using $\sigma^2(t)=t$ and the fact that $\varphi$
fixes $t$. This gives periodicity after four pullbacks, also for symmetric
powers, duals and curve Frobenius pullbacks. Over an algebraic closure,
a positive-slope subbundle would then have pullbacks of unbounded slope
inside the same bundle. The maximal slope excludes this. Absolute
Frobenius pullbacks have the same conclusion by coefficient change.
\end{proof}

\subsection{Cohomology with growing torsion}\label{tc:growing}
Set $\gamma=\varphi^4$, of degree $16$ on $C$. Pick the isomorphism
$\gamma^*\mathcal E_K\to\mathcal E_K$ of Lemma~\ref{tc:periodic}.
Clear its denominators and divide out common powers of $t$ to get a
primitive map $\psi:\gamma^*\mathcal E\to\mathcal E$. Its special
reduction is nonzero, since global Hom is a finite torsion-free
$A_0$-module and a map reducing to zero is divisible by $t$.
By Lemma~\ref{tc:special}, $F_C^{4*}E_*=B^8\oplus B^{-8}$.
Stability forces $\psi_0$ to vanish on $B^8$, giving
\[
 \psi_0=i\pi,\qquad
 \pi=F_C^{3*}c:F_C^{4*}E_*\twoheadrightarrow B^{-8},
 \qquad 0\ne i:B^{-8}\longrightarrow E_* .
\]
The adjoint of $i$ under $E_*=F_{C*}B^{-1}$ is the nonzero map
$cF_C^*i:B^{-16}\to B^{-1}$. Write $\beta$ for its section of $B^{15}$.
Pull back three more times to get
\begin{equation}\label{tc:adjacent}
 \pi\gamma^*i=\beta^8:B^{-128}\longrightarrow B^{-8}.
\end{equation}
We will use these powers of $\beta$ to force vanishing along a fixed
divisor while keeping the map nonzero at the generic point of $C$.

\begin{lemma}\label{tc:long}
Fix $\ell\ge1$ and set $j_0=\lceil\log_{16}\ell\rceil$.
For $n\ge j_0+2$, put $q=16^n$ and
$k_n=\lfloor(n-j_0)/2\rfloor$. There is a surjection of $A_0$-modules
\[
 H^1(C_{A_0},F_{\mathrm{abs}}^{4n*}\mathcal E\otimes B^{15\ell})
       \longrightarrow A_0/(t^{k_nq}).
\]
The source is a finite torsion module.
\end{lemma}
\begin{proof}
Set $D_\beta=\operatorname{div}(\beta)$ and
$P_n=\psi\,\gamma^*\psi\cdots(\gamma^{n-1})^*\psi$.
Number the factors starting at zero. The adjacent pair starting at $j$
is divisible by $\beta^{8\cdot16^j}$ modulo $t$, by
\eqref{tc:adjacent}. For $j\ge j_0$ it vanishes on the whole divisor
$\ell D_\beta$, including its multiplicities. Take the disjoint pairs
starting at $j_0,j_0+2,\ldots$. Each gives a factor of $t$ on
$(\ell D_\beta)_{A_0}$, so their product is divisible by $t^{k_n}$ there.

Thus on $C_{A_0/(t^{k_n})}$ the entries of $P_n$ belong to the ideal
of $\ell D_\beta$. This divisor comes from $C$ and remains Cartier.
Dividing by its local equation gives
\[
 (\gamma^n)^*\mathcal E\otimes B^{15\ell}
                 \longrightarrow \mathcal E/t^{k_n}\mathcal E .
\]
The special map is nonzero generically by \eqref{tc:adjacent}. To
detect it on $H^1$, use finite duality
$E_*^\vee\otimes\omega_C=F_{C*}B^3$. The sections $1,x$ generate
its generic fiber with the Frobenius scalar action. Indeed $x$ has
a simple zero at $(0,0)$, so it is not a square in $k(C)$.
The dual map sends at least one of these sections to a nonzero
section. Serre duality therefore makes the map on special $H^1$
nonzero.

The target $H^1(C_{A_0},\mathcal E)$ is free, since $H^0(C,E_*)=0$
makes multiplication by $t$ injective. On the relative curve,
$H^1$ of these flat bundles commutes with reduction modulo powers
of $t$, because coherent $H^2$ vanishes. Lift a special class with
nonzero image and project onto a unit coordinate in the target
modulo $t^{k_n}$. This gives a quotient $A_0/(t^{k_n})$.

Now make the finite flat coefficient change $t\mapsto t^q$.
It gives the asserted absolute Frobenius bundle and quotient, with
the same external twist. Properness gives finiteness of the source.
Its generic $H^1$ vanishes by semistability and Serre duality since
$15\ell>2=\deg\omega_C$, so the source is torsion.
\end{proof}

\subsection{A section ring and a distinguished principal part}\label{tc:principal}
We now pass from the bundle to a local ring. Set
\[
 Y=\mathbf P_{C_{A_0}}(\mathcal E),\qquad
 L=\mathcal O_Y(1)\otimes\pi^*B^3,\qquad
 S=\bigoplus_{j\ge0}H^0(Y,L^j),\qquad
 R=\widehat{S_{(t,S_+)}} .
\]
Write $\pi:Y\to C_{A_0}$ for the projection, with
$\pi_*\mathcal O_Y(j)=\operatorname{Sym}^j\mathcal E$ for $j\ge0$.
We omit $\pi^*$ on bundles from the curve. In the fiber coordinates
$X,Y_f$ over $U$, take
\begin{align*}
 s_0&=X, &
 s_1&=t^2yX+(1+tx)Y_f,\\
 s_2&=(1+tx)yX+x^2Y_f, &
 s_3&=(x+tx^3+t^2x^4)X+t(1+y)Y_f .
\end{align*}
Set $h=s_0$, $a=s_1+s_3$, $b=s_2$ and $J=(h,a,b)$.
We use the same notation after localization and completion.

\begin{lemma}\label{tc:cone}
The line bundle $L$ is relatively ample over $A_0$ and is generated
by $h,a,b$. For $d\ge3$ one has $S_d=J S_{d-1}$; in particular
$S_{m+2}\subseteq J^m$ for $m\ge0$. The ring $R$ is an excellent
$F$-finite normal local domain of dimension four, $t,h,a,b$ form a
system of parameters, and $R_h$ is regular.
\end{lemma}
\begin{proof}
On $V$, multiply the four columns by $z^3G_t^{-1}$. We get
\[
 (z^2,txz^3),\quad (xz^3,(1+tx+tx^2)z^4),\quad
 (0,x^2z^4),\quad (xz^2,0).
\]
These columns are regular at infinity by the orders of $x,z$.
On the special curve, $h,a$ have columns $(1,0),(x,1)$ over $U$.
At $P$, where $xz^2$ has value one, $a,b$ have values $(1,0),(0,1)$.
Thus the sections span on the special curve. Properness makes the
cokernel support have closed image in the local base, so they span
on the whole family and generate $L$.

For ampleness, pull the special bundle back twice by curve Frobenius.
It becomes $B^{14}\oplus B^{10}$ by Lemma~\ref{tc:special}.
Its tautological line is ample, so ampleness descends under the finite
pullback. Openness then gives relative ampleness of $L$.

For $j\ge1$ the minimum slope of $\operatorname{Sym}^jE_*\,B^{3j}$
is at least $5j/2>2$. Serre duality, reduction and Nakayama give
$H^1(Y,L^j)=0$. Projective-bundle cohomology also gives
$H^2(Y,L^j)=0$ for $j\ge0$. Twist the Koszul complex on $h,a,b$ by
$L^d$. For $d\ge3$ the obstruction groups $H^1(Y,L^{d-2})$ and
$H^2(Y,L^{d-3})$ vanish. Hence $S_{d-1}^{\oplus3}\to S_d$ is onto,
and iteration gives $S_{m+2}\subseteq J^m$.

Relative ampleness gives finite generation and $\operatorname{Proj}S=Y$.
After rationally trivializing $L$, its sections are described by order
inequalities at the prime divisors of the regular scheme $Y$.
Together with nonnegative grading, these express $S$ as an intersection
of integrally closed rings. Thus $S$ is normal.
We also have $\sqrt J=S_+$ by the generation just proved.
Inverting $h,a,b$ gives Laurent polynomial charts over regular opens
of $Y$, since these sections have degree one. The dimension formula
over the DVR gives height three for $S_+$ and four for $(t,S_+)$,
with $S/S_+=A_0$. Thus $t,h,a,b$ form a system of parameters.
Excellence preserves normality and regularity on $D(h)$ after
completion. Finally $F$-finiteness passes from $A_0$ through finite
type, localization and completion.
\end{proof}

Write $W_S$ for the graded canonical module and $W$ for its completed
localization. Off $V(S_+)$ the cone is the $\mathbf G_m$-bundle of
$L$. Its logarithmic fiber differential identifies the relative canonical line,
and changes of fiber coordinate add only a base differential.
The vertex section has codimension three, so reflexive extension gives
\[
 W_S=\bigoplus_{j\in\mathbf Z}H^0(Y,\omega_{Y/A_0}L^j),\qquad
 \omega_{Y/A_0}=\mathcal O_Y(-2)B^2 .
\]
Here $\det\mathcal E$ and the canonical module of $A_0$ are trivial.
Put $\mathcal D_i=(\operatorname{Sym}^i\mathcal E)^\vee$, keeping the
dual outside the symmetric power. Relative duality gives
$R^1\pi_*\mathcal O_Y(-i-2)=\mathcal D_i$ for $i\ge0$.
The graded local-cohomology calculation in Section~\ref{pre:section}
therefore identifies degree $-4$ in $H^3_{S_+}(W_S)$ with
\[
 H^2(Y,\omega_{Y/A_0}L^{-4})
       =H^1(C_{A_0},\mathcal D_4 B^{-10}).
\]
Pick $Q_0=(0,0)$, where $x$ is a parameter, and trivialize $B$ there.
Let $\eta_0$ be the class of the principal part
\[
 x^{-2}X^{-3}Y_f^{-3}.
\]
The fiber monomial is a Laurent basis element of
$H^1(\mathbf P^1,\mathcal O_{\mathbf P^1}(-6))$, and the pole maps
by the boundary for $2Q_0$. On the special curve,
$\mathcal D_4B^{-10}(2Q_0)$ has maximum slope at most $2-10+2=-6$.
Its $H^0$ vanishes, so principal parts inject into $H^1$ and
$\eta_0$ has nonzero reduction. The bundle before twisting by $2Q_0$
also has zero special $H^0$. Thus its integral $H^1$ is free over
$A_0$, and $\eta_0$ is primitive.

Take top \v Cech cohomology first in $h,a,b$, then in $t$. We get
\[
 H^4_{(t,S_+)}(W_S)=H^1_{(t)}(H^3_{S_+}(W_S)).
\]
The class $\eta=\eta_0/t$ is nonzero in degree $-4$ by primitivity.
It survives localization and completion, since this closed-point local
cohomology is the union of its finite-length submodules.
For the maximal ideal $\mathfrak m$ of $R$, the duality calculation
of \eqref{pre:canonical} gives
\[
 H^4_{\mathfrak m}(W)^\vee=\operatorname{Hom}_R(W,W)=R .
\]
Hence we regard $\eta$ as an element of $E_R$.

\subsection{The distinction between two closure operations}\label{tc:two-closures}
We use the pair closure of \eqref{pre:pair} \cite{HY03,HT}.
Over a domain $D$, finitistic closure in a module $M$ requires the
same multiplier to work in $F_D^e(L)$ for one finite submodule
$L\subset M$ containing the given element.
The finite-presentation lemma applies to these relations as follows.

\begin{lemma}\label{tc:finite-stage}
Let $(D,\mathfrak n)$ be a Noetherian local ring, let $x_1,\ldots,x_d$
generate an $\mathfrak n$-primary ideal, and let $V$ be finite. Put
$Q_N=V/(x_1^N,\ldots,x_d^N)V$, with transition maps multiplication by
$x_1\cdots x_d$. Suppose $v\in H^d_{\mathfrak n}(V)$ has a representative
$v_{N_0}\in Q_{N_0}$. Suppose $v$ is in the tight closure of zero
for a pair in one finite submodule of $H^d_{\mathfrak n}(V)$.
Then the image of $v_{N_0}$ in some single $Q_N$ is in the same pair
tight closure. The assertion applies to ordinary closure too.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{pre:stage} to the system \eqref{pre:stages}, with
$M=V$, $I=(x_1,\ldots,x_d)$ and prescribed representative $v_{N_0}$.
It gives a map from the finite witnessing submodule $L$ to one $Q_N$
sending $v$ to that representative. Applying $F_D^e$ carries every
closure relation to $Q_N$, with the same multiplier and this fixed $N$.
\end{proof}

\begin{proposition}\label{tc:pair}
The element constructed above satisfies
\[
 \eta\in 0_{E_R}^{*J^{10/3}}
     \setminus 0_{E_R}^{*\mathrm{fg},J^{10/3}} .
\]
In fact $hJ^{\lceil10q/3\rceil}\eta^{[q]}=0$ for all sufficiently large $q$.
\end{proposition}
\begin{proof}
Set $q=2^e$ and $m=\lceil10q/3\rceil$. On each degree-one chart,
Frobenius raises the transition functions of $W_S$ to their $q$th
powers and multiplies the generator degrees by $q$.
By Lemma~\ref{pre:top-cech} we can compute $\eta^{[q]}$ in top
\v Cech cohomology. For a product $g$ of $m$ of the sections $h,a,b$,
the relative class $h g\eta_0^{[q]}$ belongs to the second cohomology of
\[
 \omega_{Y/A_0}^{\otimes q} L^{-4q+m+1}
    =\mathcal O_Y(-6q+m+1)B^{-10q+3m+3}.
\]
The exponent of $B$ is at least three. If the fiber degree is at
least $-1$, the $H^2$ vanishes. Otherwise it is curve $H^1$ of a
dual symmetric power with this twist. Lemma~\ref{tc:periodic} and
Serre duality give zero generic $H^1$. Thus the integral group is
$t$-torsion and its $H^1_{(t)}$ vanishes. Applying this to the
generators $g$ of $J^m$ gives $hJ^m\eta^{[q]}=0$, also after completion.

For the finite-witness argument, fix $D\ge1$ and take $q=16^n$, $e=4n$.
Set
\[
 m_q=\frac{10q+2}{3},\qquad s_q=m_q+2,\qquad
 r=\frac{8q-14}{3}-D,\qquad
 M_{q,D}=H^1(C_{A_0},\mathcal D_rB^{3D+8}).
\]
We take $q$ sufficiently large for all symmetric exponents below to
be nonnegative. We first show that the Frobenius multiples of our
single class fill $M_{q,D}$. Consider
\begin{equation}\label{tc:coeff}
 S_{s_q}\longrightarrow M_{q,D},\qquad
          g\longmapsto h^Dg\eta_0^{[q]} .
\end{equation}
Multiplication gives fiber degree $-6q+D+s_q=-r-2$ and base exponent
$-10q+3D+3s_q=3D+8$, as required. At $Q_0$ we have $h=X$ and
Frobenius gives the principal part $x^{-2q}X^{-3q}Y_f^{-3q}$.
For $0\le j\le r$ use the degree-$s_q$ coefficient
\[
 X^{3q-1-D-j}Y_f^{(q+11)/3+D+j}
\]
Its exponents are nonnegative for large $q$, including at $j=0,r$.
Multiplying by $h^D X^{-3q}Y_f^{-3q}$ gives
$X^{-j-1}Y_f^{-(r-j+1)}$ with coefficient one. These form a Laurent
basis for the target fiber cohomology. Hence coefficients modulo
$x^{2q}$ prescribe all target principal parts along $2qQ_0$.

To choose these coefficients globally, use
$\operatorname{Sym}^{s_q}E_* B^{3s_q}(-2qQ_0)$, whose minimum slope
is at least $5s_q/2-2q=(19q+20)/3>2$. On the target, adding the
same pole gives $\mathcal D_rB^{3D+8}(2qQ_0)$ with minimum slope at least
\[
 -r/2+3D+8+2q=2q/3+7D/2+31/3>2.
\]
Duality makes both special $H^1$ groups vanish, and reduction and
Nakayama give the vanishings over $A_0$. The source divisor sequence
now lifts the coefficient jets to $S_{s_q}$. The target divisor
sequence sends the principal parts onto $M_{q,D}$.
This proves surjectivity of \eqref{tc:coeff}. Lemma~\ref{tc:cone}
also gives $S_{s_q}\subseteq J^{m_q}$, so these coefficients are allowed.

We next give $M_{q,D}$ a quotient whose torsion order grows with $q$.
Set $\ell=D+1$ and $a_D=15\ell-(3D+8)=12D+7$ to obtain the twist in
Lemma~\ref{tc:long}. Put $b_q=r-q\ge0$. Riemann--Roch gives
\[
 \chi(\operatorname{Sym}^{b_q}\mathcal E_K\, B^{a_D})
       =(b_q+1)(a_D-1)>0 .
\]
Choose a nonzero generic section and clear denominators, then divide
by its largest common power of $t$. We get an integral section
$\sigma$ nonzero on both fibers. Its zero scheme is proper with finite
fibers, hence finite over $A_0$. Multiply the Frobenius monomials by
$\sigma$ to obtain
\[
 F_{\mathrm{abs}}^{e*}\mathcal E\otimes B^{-a_D}
    \longrightarrow\operatorname{Sym}^{q}\mathcal E\otimes B^{-a_D}
    \longrightarrow\operatorname{Sym}^{r}\mathcal E .
\]
Off that zero scheme the images of $X^q,Y_f^q$ are independent in each
fiber, so the map is locally a split injection. Dualize, use
$\mathcal E^\vee\simeq\mathcal E$, and twist by $B^{3D+8}$.
The cokernel has finite support over the affine base and zero $H^1$.
The kernel has zero $H^2$ on the relative curve. We obtain
\begin{equation}\label{tc:long-target}
 M_{q,D}\ \twoheadrightarrow\
 H^1(C_{A_0},F_{\mathrm{abs}}^{e*}\mathcal E\, B^{15\ell})
 \ \twoheadrightarrow\ A_0/(t^{k_nq}),
\end{equation}
where the last map is Lemma~\ref{tc:long} and $k_n\to\infty$ for
this fixed $D$.

Now suppose $\eta$ had a finite pair witness. Write
$\eta_0=w/(hab)^{N_0}$ in relative top \v Cech cohomology, with
$N_0\ge1$ and $w\in W_S$ homogeneous.
Apply Lemma~\ref{tc:finite-stage} with $V=W$ and parameters $t,h,a,b$.
For some fixed $N\ge N_0$ the element
\[
 v_N=t^{N-1}(hab)^{N-N_0}w
 \quad\text{in}\quad Q_N=W/(t^N,h^N,a^N,b^N)W
\]
has a pair witness. Its numerator comes from writing $\eta_0/t$ over
the denominator $t^N(hab)^N$. Keep $N$ fixed and choose
$h^D\in\tau_b(R)$ with $D\ge1$, using $F$-finiteness and regularity
of $R_h$ \cite[Proposition 3.23(ii),(iii)]{Schwede11}.
Use this $D$ in the two surjections above.

For every $g\in J^{m_q}$, the element $g v_N^{[q]}$ is in
$0^*_{F_R^eQ_N}$. Indeed the original pair witness applies at further
powers $q'$ because $q'\lceil10q/3\rceil\ge\lceil10qq'/3\rceil$.
The test element $h^D$ therefore kills $g v_N^{[q]}$.
The radical of $(t,h,a,b)$ in $S$ is the closed vertex, so these
quotients and their Frobenius transforms have finite length.
Frobenius base change thus identifies them with their quotients before
localization and completion. In particular, for every $g\in S_{s_q}$,
\[
 t^{(N-1)q}h^Dg(hab)^{(N-N_0)q}w^{[q]}
 \ \in\ (t^{Nq},h^{Nq},a^{Nq},b^{Nq})F_S^eW_S .
\]
Divide by $(hab)^{Nq}$ in relative top \v Cech cohomology.
The terms with $h^{Nq},a^{Nq},b^{Nq}$ are coboundaries, leaving
\[
 t^{(N-1)q}\alpha\in t^{Nq} M_{q,D},\qquad
       \alpha=h^Dg\eta_0^{[q]} .
\]
Since $t$ has degree zero, take the homogeneous summand $M_{q,D}$
on both sides. Surjectivity of \eqref{tc:coeff} gives this relation
for every $\alpha$ in $M_{q,D}$. Choose $n$ with $k_n>N$, then
use \eqref{tc:long-target} to pick $\alpha$ mapping to one in
$A_0/(t^{k_nq})$. The relation would make $t^{(N-1)q}$ divisible
by $t^{Nq}$ in this quotient, a contradiction.
\end{proof}

\subsection{Removing the pair by a cubic cover}\label{tc:cubic}
To turn the pair relation into ordinary tight closure, we use a cube
root of seven linear factors. Its $q$th power contributes about
$7q/3$ factors, and multiplying by one more linear form contributes
$q$. To distinguish their coefficients, take independent
$\lambda_1,\ldots,\lambda_7$ and set
\[
 k'=k(\lambda_1,\ldots,\lambda_7),\quad
 A_1=R[\lambda_1,\ldots,\lambda_7]_{\mathfrak m R[\lambda_1,\ldots,\lambda_7]},
 \qquad A=\widehat{A_1}.
\]
The ring $A$ has dimension four and residue field $k'$. Set
\begin{equation}\label{tc:cubic-ring}
 \ell_i=h+\lambda_i a+\lambda_i^3 b,\qquad
 F=\prod_{i=1}^7\ell_i,\qquad T=A[Z]/(Z^3-F).
\end{equation}
The exponents $0,1,3$ distinguish the terms under Frobenius.
Their derivatives will also make the branch divisor simple normal
crossings on $D(h)$.

\begin{lemma}\label{tc:carry}
If $I$ is generated by three elements in characteristic $p$, $Q$ a
power of $p$, and $u,v\ge0$ integers with $u\ge2(Q-1)$, then
\[
           I^u(I^v)^{[Q]}=I^{u+Qv}.
\]
In particular, for $q=4^j$ the ideal in $R$ generated by all
coefficients of $\ell_1^q F^{(q-1)/3}$ as a polynomial in the
$\lambda_i$ is precisely $J^{(10q-7)/3}$.
\end{lemma}
\begin{proof}
Pick a monomial of degree $u+Qv$ in the three generators and reduce
its exponents modulo $Q$. Their residue sum is at most $3(Q-1)$
and congruent to $u$ modulo $Q$. A sum exceeding $u$ would therefore
be at least $u+Q>3(Q-1)$. Add back multiples of $Q$ until the sum
is $u$, without exceeding the original exponents.
What remains has each exponent divisible by $Q$ and total degree
$Qv$, giving the factorization.

For $q=4^j$ we have $(q-1)/3=1+4+\cdots+4^{j-1}$.
A choice in $\ell_i^{4^l}$ gives a digit $0,1$ or $3$ at position
$l$ in the exponent of $\lambda_i$. The factor $\ell_1^q$ gives
one additional digit at position $j$ for $\lambda_1$.
Thus every selection is recorded by a distinct parameter monomial,
and the coefficient ideal is
\[
 J^{[q]}\prod_{l=0}^{j-1}(J^7)^{[4^l]}
       =J^{[q]}J^{7(q-1)/3}=J^{(10q-7)/3}.
\]
For the middle equality apply the first assertion repeatedly with
$u=7$, $Q=4$. For the last, take $u=7(q-1)/3\ge2(q-1)$ and $Q=q$.
\end{proof}

\begin{lemma}\label{tc:cover}
The ring $T$ is a complete excellent $F$-finite normal local domain
of dimension four with residue field $k'$. Some $h^D$, $D\ge1$,
belongs to $\tau_b(T)$.
\end{lemma}
\begin{proof}
Work first over the normal excellent ring $A_1$.
Over $\operatorname{Frac}R$ the factors of $F$ involve distinct
variables and are relatively prime. Each is squarefree, since
$\ell_i+\lambda_i\partial_{\lambda_i}\ell_i=h\ne0$.
A height-one prime with nonzero contraction to $R$ is extended from
a height-one prime, by flat going down and height. At its DVR one
of $h,a,b$ is a unit because $\operatorname{ht}J=3$.
Gauss's lemma then gives valuation zero for $F$.
Thus $F$ has reduced divisor on $A_1$.
As a nonzero nonunit, it has a prime divisor of valuation one.
Eisenstein there shows that $T_1=A_1[Z]/(Z^3-F)$ is a domain.

Finite freeness preserves $S_2$, since heights agree and regular
sequences remain regular. At height one away from $F$ the derivative
$3Z^2$ is a unit, so the extension is étale.
Over a divisor of $F$, the maximal ideal upstairs is generated by
$Z$, giving a DVR. Hence $T_1$ is normal by Serre's criterion.
Its closed fiber $k'[Z]/(Z^3)$ is local, and finiteness identifies
its completion with $T$. Excellence preserves normality.
Dimension four, residue field $k'$, excellence and $F$-finiteness
follow from the construction.

We want a test element which comes from $R$, so consider $T_h$.
The base $A_h$ is regular, since $R_h$ is regular and the maps
$R\to A_1\to A$ are regular. Here the first is essentially smooth
and the second is completion of an excellent ring.
The derivations $\partial_{\lambda_i}$ extend continuously to $A$.
On $\ell_i=0$ the value of $\partial_{\lambda_i}\ell_i$ is
$h/\lambda_i$, a unit on $D(h)$. For two vanishing factors the
derivatives give a diagonal unit minor. Their cotangent classes are
therefore independent, since derivations send the square of a maximal
ideal into that ideal. Three factors cannot vanish there, since the
determinant of their rows $(1,\lambda_i,\lambda_i^3)$ is a unit
in $k'$ and would force $h=a=b=0$.
Thus at most two factors vanish, and they belong to a regular system
of parameters.

The cover is étale with no vanishing factor and regular with one.
With two, write it as $Z^3=u xy$ over a regular local ring $D$,
with $u$ a unit and $x,y$ parameters. It is the degree-zero part of
the $\mathbf Z/3$-graded algebra
\[
       D[r,s]/(r^3-ux,\ s^3-y),\qquad \deg(r)=1,\quad\deg(s)=-1,
\]
which is regular. Indeed it has dimension $\dim D$ and a unique
closed point, with parameters $r,s$ and the remaining base parameters.
Its degree-zero part has basis $1,rs,(rs)^2$ and identifies with the
cover under $Z=rs$. Projecting to degree zero gives a retraction.
Strong $F$-regularity descends along this retraction, so $T_h$ is
strongly $F$-regular. Localization of the big test ideal gives a
power $h^D$ in $\tau_b(T)$
\cite[Proposition 3.23(ii),(iii)]{Schwede11}.
\end{proof}

To extract coefficients from a finite witness over $T$, we need them
all in one finite module over $R$. We use the following fact.
\begin{lemma}\label{tc:scalar-extension}
For a complete equicharacteristic local ring $(R,\mathfrak m,k)$
with coefficient field $k$, put
$A=\widehat{R[\boldsymbol\lambda]_{\mathfrak m R[\boldsymbol\lambda]}}$
and $k'=k(\boldsymbol\lambda)$. There are identifications
\[
 E_A=A\otimes_R E_R=E_R\otimes_k k'.
\]
Every finite $A$-submodule of $E_A$ is contained in $A\otimes_R N$
for some finite $R$-submodule $N$ of $E_R$. In characteristic $p$,
for such $N$ one has
\[
 F_A^e(A\otimes_RN)=A\otimes_R F_R^eN=F_R^eN\otimes_k k'.
\]
\end{lemma}
\begin{proof}
For each $l$ we have $A/\mathfrak m^l A=(R/\mathfrak m^l)\otimes_k k'$.
Indeed, after inverting the nonzero polynomials in $k[\boldsymbol\lambda]$,
all further required denominators are units modulo a nilpotent ideal.

Represent $E_R$ by the continuous dual
$\varinjlim_l\operatorname{Hom}_k(R/\mathfrak m^l,k)$.
Its one-dimensional socle is essential. For injectivity, take a map
from an ideal into this dual and evaluate at one.
Its generator images are killed by some $\mathfrak m^l$.
Artin--Rees makes the resulting functional continuous in the induced
topology, so it extends over a finite quotient of $R$.
This extends the module map. The same description over $k'$, and
finite-dimensional duality at each quotient, give the formula for $E_A$.

Expand generators of a finite $A$-submodule in pure tensors.
Their finitely many $E_R$ coefficients generate a finite-length module
$N$, whose extension $N\otimes_k k'=A\otimes_RN$ contains the submodule.
The first Frobenius equality is tensor associativity along the
Frobenius square. The second uses the quotient calculation above,
since $F_R^eN$ has finite length.
\end{proof}

\begin{proposition}\label{tc:ordinary}
For the ring $T$ in \eqref{tc:cubic-ring} one has
$\tau_b(T)\subsetneq\tau_{\mathrm{fg}}(T)$.
\end{proposition}
\begin{proof}
The coefficient of $Z^2$ in a product gives a perfect pairing on $T$.
Its matrix on $1,Z,Z^2$ is antidiagonal with entries one, so
$\operatorname{Hom}_A(T,A)=T$. By adjunction,
$\operatorname{Hom}_A(T,E_A)$ is injective over $T$, supported at the
maximal ideal and with one-dimensional socle over $k'$.
It is therefore $E_T=T\otimes_A E_A$. Set
\[
                 \xi=Z\ell_1(\eta\otimes1)\in E_T .
\]
We first check $\xi\ne0$. If $J\eta=0$, then $J^{[q]}$ kills
$\eta^{[q]}$ in $F_R^e(R\eta)$. But
$J^{3q-2}\subseteq J^{[q]}$ and $\lceil10q/3\rceil\ge3q-2$,
so $R\eta$ would witness pair closure with multiplier one.
This contradicts Proposition~\ref{tc:pair}, hence $J\eta\ne0$.
Independence of $1,\lambda_1,\lambda_1^3$ gives
$\ell_1(\eta\otimes1)\ne0$, and multiplication by $Z$ places it
in a free coordinate.

Fix $q=2^e$ and write $q=3m+r$, with $r=1$ or $2$.
Since $Z^q=Z^rF^m$, the coefficient polynomial is $\ell_1^qF^m$.
Its coefficients lie in $J^{q+7m}$, and
\[
 \lceil10q/3\rceil-(q+7m)=\lceil7r/3\rceil\le5.
\]
Thus multiplication by $h^5$ puts the coefficients in
$J^{\lceil10q/3\rceil}$. One more $h$ applies Proposition~\ref{tc:pair},
giving $h^6\xi^{[q]}=0$ in $F_T^eE_T$ for all large $q$,
by tensor Frobenius base change.
Hence $\xi$ is in big closure.

Suppose it had a finite witness. Apply Lemma~\ref{tc:scalar-extension}
to the three coordinates of its generators and include $\eta$ in $N$.
The witness persists in $T\otimes_RN$ for this fixed finite
$R$-submodule $N\subset E_R$.
Every $\xi^{[q]}$ is in ordinary tight closure there after tensor
Frobenius, because its relations are those at subsequent powers.
The test element $h^D$ of Lemma~\ref{tc:cover} kills all these images.

Take $q=4^j$. Here $Z^q=ZF^{(q-1)/3}$, so reading the $Z$ coordinate
in $T\otimes_R F_R^{2j}N$ gives
\[
 h^D\ell_1^q F^{(q-1)/3}\eta^{[q]}=0
       \quad\text{in }F_R^{2j}N\otimes_k k'.
\]
The coefficients lie in the $k$-space $F_R^{2j}N$, where independence
of the parameter monomials forces each coefficient to vanish.
By Lemma~\ref{tc:carry} this gives $h^D J^{d_q}\eta^{[q]}=0$,
with $d_q=(10q-7)/3$. The required pair exponent is $d_q+3$,
so we have the relation for every $q=4^j$.

For $2q$, apply tensor Frobenius once more and use
$J^{2d_q+3}\subseteq(J^{d_q})^{[2]}$ from Lemma~\ref{tc:carry}.
Since $\lceil20q/3\rceil=2d_q+5$, the fixed multiplier $h^{2D}$
works for both $q$ and $2q$. Thus the same $N$ witnesses pair closure
at every large power of two, contradicting Proposition~\ref{tc:pair}.
We have $\xi\in0^*_{E_T}\setminus0^{*\mathrm{fg}}_{E_T}$.
Finally apply Lemma~\ref{pre:matlis} and \eqref{pre:test} over the
complete ring $T$ to obtain the strict inclusion of test ideals.
\end{proof}

\subsection{Polynomial certificate for the generic comparison}\label{tc:comparison-matrix}
We compute the comparison map of Lemma~\ref{tc:periodic} on $U$ and
$V$ over $k=\mathbf F_2$. Set $u'=t/(1+t)$ and $d=(1+t)^2$. To form
$G_t^{[4]}$ in \eqref{tc:matrix}, replace $x,y$ by $x^4,y^4$ and
keep $t$ fixed. On $U$ take
\[
 M=
 \begin{pmatrix}t&x^2+t(1+x^6)\\0&1\end{pmatrix}
 \begin{pmatrix}t&x\\0&1\end{pmatrix}
 O,\qquad O=\sum_{r=0}^5 t^r O_r .
\]
For each $O_r$ the table gives its entries in the form $A+By$ with
$A,B\in k[x]$. A dash denotes zero.
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{cc|ll@{\qquad}cc|ll}
 r&ij&A&B&r&ij&A&B\\ \hline
 0&11&1&-& 3&11&x^5+1&x^2+1\\
 0&12&x^3+1&-&3&12&x^5+x^3+x^2&x^3+x^2+1\\
 0&21&-&-&3&21&x^4+x^3+x^2&1\\
 0&22&1&-&3&22&x^4+x&x^3+x^2+1\\[2pt]
 1&11&x^4+x&-&4&11&x^5+x^3+1&x^2+1\\
 1&12&x^2&x^2&4&12&\multicolumn{2}{l}{\text{given below}}\\
 1&21&x+1&-&4&21&x^5+x^3+x+1&x^2+x+1\\
 1&22&x^3&-&4&22&x^5+x^4+x^3+x^2&x^3+x^2+1\\[2pt]
 2&11&x^4+x^3+x+1&-&5&11&-&-\\
 2&12&x^3+x^2+x+1&x^3+x^2+1&5&12&-&-\\
 2&21&x^4+x+1&1&5&21&x^5+x^2+x+1&x^2+x+1\\
 2&22&x^3+x^2+1&x^2+1&5&22&x^6+x^3+x&x^4+x^3+x
\end{array}
\]}
The remaining entry is
\[
 (A_{4,12},B_{4,12})=(x^6+x^5+x^4+x^3+x^2+x,\ x^4+x^3+x^2+x+1).
\]
On $V$ the frame relation gives the matrix $N/d$ with
\begin{equation}\label{tc:chart-check}
 N=\operatorname{adj}(G_t^{[4]})\,M\, (dG_{u'}).
\end{equation}
Indeed $\det(G_t)=1$ and $d$ clears the denominators of $G_{u'}$.
Reduction modulo $y^2+y+x^5$ gives
\[
 \det O=1+t+t^2+t^7,\qquad
 \det M=t^2(1+t+t^2+t^7).
\]
Here is a direct check of the determinants and the poles of $N$.
Represent $t^i x^j y^b$ by $(i,j,b)$, with $b=0,1$, adding by
toggling triples. To multiply, add the first two indices to get
$(I,J)$ and add the last indices. A last sum of zero or one gives
one triple. A last sum of two gives $(I,J,1)$ and $(I,J+5,0)$
by the curve equation. Start with $(0,-3,1)$ for $z$ and
$(0,-2,1),(0,-2,0)$ for $w$. Use $z^4,w^4,x^4$ for $G_t^{[4]}$,
and replace $1,t,t^2$ in $G_t$ by $1+t^2,t+t^2,t^2$ for $dG_{u'}$.
Multiplication in \eqref{tc:chart-check} gives
\[
 \begin{array}{c|rrrr}
 (i,j)\text{ in }N &11&12&21&22\\ \hline
 \#\text{ surviving triples} &36&26&62&26\\
 \max\{\,2J+5b:(I,J,b)\text{ survives}\,\}&0&0&0&0
 \end{array}
\]
All powers of $t$ are nonnegative. The last row makes every surviving
monomial regular at $P$, since $\operatorname{ord}_P(x)=-2$ and
$\operatorname{ord}_P(y)=-5$. Elsewhere on $V$, $x$ is invertible.
As $d$ is a unit, $N/d$ is regular on $V$.
The two matrices agree under the frame change and have determinant
invertible over $K$. This gives
$\mathcal E_{u',K}\simeq\varphi^{2*}\mathcal E_K$.

\section{The discrepancy in odd characteristic}
\label{odd:modular}
Fix an odd prime $p$. We prove Theorem~\ref{thm:gap} using a modular
curve to construct the required family of bundles. Full level at $J$
makes one fiber trivial. Added levels at $\ell$ make another fiber
geometrically stable. The resulting nonconstant moduli map will force
a stable, Frobenius-unstable boundary fiber, while its generic fiber
remains periodic under curve Frobenius.

\subsection{The modular curve and its family}

Put $Q=p^3$ and $F=\FF_Q(T)$. Pick distinct elements
$0,1,j,\ell,o\in\FF_Q$. Set
\[
 K=\FF_{Q^2}(T),\qquad
 D=K\oplus Ku,\qquad
 u^2=T(T-1),\quad ua=a^Qu\quad(a\in\FF_{Q^2}).
\]
The cyclic quaternion algebra $D$ is ramified at $0,1$ and split
elsewhere, including infinity. At a rational finite place the constant
quadratic extension is unramified of degree two. The invariant is
therefore half the valuation of $T(T-1)$ modulo $\mathbb Z$.
This calculation also works in characteristic two. Fix the maximal
order $\FF_{Q^2}[T]\oplus\FF_{Q^2}[T]u$ away from infinity and extend
it to an order sheaf on $\PP^1$.

Let $J$ be the place $T=j$, and write
\[
 C=\operatorname{Ell}_{J,o}
\]
for the characteristic-$o$ fiber of the fine moduli curve of $D$-elliptic
sheaves with full level $J$, modulo index shift. It is smooth and
projective by \cite[Theorem~3.1]{Pap08}. We need the component calculation
at other full levels as well. With the level-group action understood,
\cite[proof of Proposition~3.2]{Pap08} gives
\begin{equation}\label{odd:components}
 \pi_0(\operatorname{Ell}_{I,\bar o})
   =\FF_Q^\times\backslash\OO_I^\times.
\end{equation}
For $I=J$ there is just one component, so $C$ is geometrically connected.
Keep this level and add full level $n\ell$. With $t=T-\ell$ and
$B_n=\FF_Q[t]/(t^n)$ we get the tower
\[
 X_n=\operatorname{Ell}_{J+n\ell,o}\longrightarrow C.
\]

\begin{lemma}\label{odd:monodromy}
Each $X_n\to C$ is a finite \'etale $\GL_2(B_n)$-torsor.  The compatible
tower gives a continuous representation
\[
 \rho:\pi_1(C)\longrightarrow\GL_2(\FF_Q[[t]])
\]
whose geometric image is exactly $\SL_2(\FF_Q[[t]])$.
\end{lemma}
\begin{proof}
Since $\ell$ avoids the characteristic, pole and ramification places,
the restriction at $n\ell$ is an \'etale $\tau$-module.
Use $D_{n\ell}\simeq M_2(B_n)$. Morita equivalence identifies a full
level with a Frobenius-compatible frame of a rank-two $B_n$-module.
The group $\operatorname{Res}_{B_n/\FF_Q}\GL_2$ is smooth and connected,
with reduction $\GL_2$ and successive additive congruence quotients.
Its Lang map therefore gives a finite \'etale frame torsor
\cite{Lang56}. The group of $\FF_Q$-points is $\GL_2(B_n)$.
Full level at $J$ kills automorphisms, so this is a torsor of schemes.

By \eqref{odd:components} its geometric components are
\[
 \FF_Q^\times\backslash(\FF_Q^\times\times B_n^\times)
       \simeq B_n^\times,
 \qquad[(a,b)]\longmapsto b/a.
\]
Changing the $n\ell$-frame acts by determinant on $b/a$. Thus the
component stabilizer, and hence the geometric monodromy, is
$\SL_2(B_n)$. Pick compatible frames to define $\rho$. Its geometric
image is closed and surjects onto $\SL_2(B_n)$ for every $n$,
so it is the full inverse limit.
\end{proof}

In particular $g(C)\ge2$, since geometric \'etale fundamental groups
in genera zero and one are respectively trivial and abelian.
The residual representation is absolutely irreducible. Indeed, the
upper and lower elementary transvections in $\SL_2(\FF_Q)$ have
different unique invariant lines. For the genus, apply
\cite[Theorem~5.3]{Pap09} with one rational full level and two rational
ramified places. We obtain
\[
 2-2g(C)=-2Q(Q-1)^2,\qquad g(C)=1+Q(Q-1)^2.
\]

\subsubsection{The algebraic family and its boundary}
Set $k=\mathbb F_{Q^2}$ and $U=\mathbb P^1_k\setminus\{0,1,o,\infty\}$.
We now fix the curve $C_k$ and vary $T$ in $U$.
\begin{lemma}
\label{odd:algebraic-modular-parameter}
There is a rank-two bundle $\mathcal E$ on $C_k\times U$ with trivial
underlying determinant and with an isomorphism
\begin{equation}
 \bigl(F_{C_k}^{Q^2}\times\operatorname{id}_U\bigr)^*\mathcal E
       \simeq\mathcal E.
 \label{odd:algebraic-periodicity}
\end{equation}
Here $F_{C_k}^{Q^2}$ raises functions on the curve over $k$ to the
$Q^2$th power. The map in \eqref{odd:algebraic-periodicity} fixes $T$.
At $T=\ell$ the completed bundle agrees with the rank-two bundle from
the full-level tower up to an inner Morita change and an arithmetic
scalar Frobenius twist. Every geometric fiber is semistable. The
generic fiber is geometrically stable. The moduli map
\[
 f:U\longrightarrow \operatorname{SU}_{C_k}(2,\mathcal O)
\]
is nonconstant and extends uniquely over $\mathbb P^1_k$.
The image of the extended map is a projective curve.
\end{lemma}

\begin{proof}
Let $\mathcal M_i$ be the rank-four bundles with right $D$-action on
$\mathbb P^1_T\times C$ in the elliptic-sheaf diagram. Its maps
\[
 j_i:\mathcal M_i\longrightarrow\mathcal M_{i+1},\qquad
 t_i:(\operatorname{id}_{\mathbb P^1}\times F_C^Q)^*\mathcal M_i
             \longrightarrow\mathcal M_{i+1}
\]
are $D$-linear, their squares commute, and their cokernels are supported
on $\infty\times C$ and $o\times C$, respectively \cite[\S3]{Pap08}.
Both maps are therefore invertible on $U\times C$. The $j_i$ identify
the restrictions of the $\mathcal M_i$ and all the maps $j_i^{-1}t_i$.
These identifications respect composition of integer shifts. Thus they
give a bundle $\mathcal M$ with curve-Frobenius isomorphism on the fine
moduli problem modulo index shift.

Over $k$ the maximal order on $U$ becomes a matrix algebra by
\[
 \alpha\longmapsto
 \begin{pmatrix}\alpha&0\\0&\alpha^Q\end{pmatrix},
 \qquad
 u\longmapsto
 \begin{pmatrix}0&T(T-1)\\1&0\end{pmatrix}.
\]
An element of $k\setminus\FF_Q$ gives the diagonal idempotents, and
$u$ gives the off-diagonal units since $T(T-1)$ is invertible on $U$.
Apply the Frobenius isomorphism twice so that it fixes $k$ and $e_{11}$.
Morita equivalence then gives the rank-two bundle
$\mathcal E=\mathcal M e_{11}$ and \eqref{odd:algebraic-periodicity}.
At $\ell$ any two matrix trivializations over the complete DVR differ
by an inner automorphism. Their Morita modules differ by a free
coefficient line, and an arithmetic scalar twist has trivial geometric
monodromy. This proves the completion statement.

The residue field at a closed point of $U$ is finite. Thus some iterate
of the curve-Frobenius isomorphism is an absolute Frobenius isomorphism
on that fiber. The degree is zero, and a positive-slope subbundle would
acquire unbounded slope inside a fixed bundle. This proves geometric
strong semistability there. Openness gives semistability on all of $U$.

Now consider the determinant map $U\to\Pic^0(C_k)$. It extends over
$\mathbb P^1_k$ by properness and is constant since the Albanese of
$\mathbb P^1_k$ is zero. Full level at $J$ makes its value at $j$
trivial. Put $D_0=\det\mathcal E$ and let $\pi_U:C_k\times U\to U$.
Each geometric restriction of $D_0$ has a one-dimensional space of
sections. Cohomology and base change makes $\pi_{U*}D_0$ a line bundle,
with evaluation $\pi_U^*\pi_{U*}D_0\to D_0$ an isomorphism on every
fiber. Hence it is an isomorphism everywhere. Since $\Pic(U)=0$,
the determinant is trivial over $k$.

We can now compare the moduli points at $j$ and $\ell$. The $J$-level
frame respects the index shifts and gives
\[
 \mathcal E_j=(D_J\otimes\mathcal O_{C_k})e_{11}
       \simeq\mathcal O_{C_k}^{\oplus2}.
\]
To prove stability at $\ell$, pass to a connected proper finite \'etale
cover trivializing the residual local system. A line subbundle of
nonnegative degree would pull back to a constant line in the trivial
bundle. Descent would make it $\operatorname{SL}_2(\mathbb F_Q)$-invariant,
contrary to the transvection calculation. Thus $\mathcal E_\ell$ is
geometrically stable, and so is the generic fiber by openness.
Since $\mathcal E_j$ is strictly semistable, $f$ is nonconstant.
The projectivity results \cite[Th\'eor\`eme~17]{Seshadri82},
\cite[\S2 and Proposition~2.1]{Hoffmann12} extend $f$ uniquely over
$\mathbb P^1_k$ by the valuative criterion.
\end{proof}

\begin{proposition}
\label{odd:family}

For at least one
\[
 a\in\{0,1,o,\infty\},
\]
the point $f(a)$ is stable and its pullback by $F_{C_k}^{Q^2}$ is
unstable. Put $A=\widehat{\mathcal O}_{\mathbb P^1_k,a}$ and
$K=\operatorname{Frac}(A)$. There is a rank-two bundle $\mathcal E_A$
on $C_k\times\operatorname{Spec}(A)$ with trivial determinant. Its
special fiber represents $f(a)$. Its generic fiber is isomorphic over
$K$ to the base change of $\mathcal E_{k(T)}$.  
\end{proposition}

\begin{proof}
Let $\mathcal V$ be pullback by $F_{C_k}^{Q^2}$ on
$\operatorname{SU}_{C_k}(2,\mathcal O)$, defined where the pullback is
semistable. For the ample determinant-of-cohomology polarization
$\Theta$ of \cite[Theorem~3.7]{Hoffmann12}, we have on this domain
\[
 \mathcal V^*\Theta\simeq\Theta^{\otimes Q^2}.
\]
Here is the degree calculation we need. Put $\Phi=F_{C_k}^{Q^2}$,
$b=Q^2$, and pick a line $M_0$ of degree $g-1$ after finite constant
extension if necessary. Projection formula identifies the determinants
of cohomology of $\Phi^*E\otimes M_0$ and $E\otimes\Phi_*M_0$.
The latter coefficient bundle has rank $b$ and degree $b(g-1)$.
Thus $[\Phi_*M_0]-b[M_0]=[M]-[\mathcal O]$ in $K_0(C)$ for a
degree-zero line $M$. Write $M$ as a divisor and use its point exact
sequences. The extra determinant factors involve $\det E$ and cancel
in a family with fixed trivial determinant class, since the divisor
has degree zero. The remaining constant line contributes degree zero.
This works also in characteristic two and requires only the determinant
class.

Suppose all four boundary values lay in the domain of $\mathcal V$.
Periodicity gives $\mathcal V\circ f=f$ on $U$, and then on $\mathbb P^1_k$.
Taking degrees would give
\[
 \deg f^*\Theta=Q^2\deg f^*\Theta,
\]
contrary to $\deg f^*\Theta>0$, since $f$ is nonconstant and $\Theta$ is ample.
Pick a boundary value
with unstable pullback. It is stable, since a strictly semistable
rank-two bundle of degree zero is an extension of degree-zero lines.
Every Frobenius pullback of that extension is still semistable.

To lift this point over $A$, pull back the stable moduli gerbe along
$\operatorname{Spec}(A)\to\operatorname{SU}_{C_k}(2,\mathcal O)$.
We fix the trivial determinant class. Allowing scalar automorphisms makes
it a $\mathbb G_m$-gerbe. It is neutral because
\[
 \operatorname{Br}(A)=\operatorname{Br}(k)=0
\]
for a complete DVR with finite residue field
\cite[Chapter~IV, Corollaries~2.12--2.13]{Milne}.
Choose a lift $\mathcal E_A$. Its determinant comes from $A$ and is
trivial since $\operatorname{Pic}(A)=0$. Over $K$ it and the original
bundle represent the same stable point. Their isomorphism sheaf is
a $\mathbb G_m$-torsor, trivial since $H^1(K,\mathbb G_m)=0$.
Thus the lift has exactly the required generic and special fibers.
\end{proof}

\subsection{Long Frobenius torsion from one comparison map}
\label{odd:torsion}

Use the family of \cref{odd:family}, with special fiber $E_0$ and
uniformizer $t$ of $A$. Pick a sufficiently high iterate $\varphi$
of the periodic curve Frobenius to fix its finite field of definition.
Write $B$ for its degree. It fixes $t$.
Geometric stability makes the generic endomorphisms scalar, so
$H^0(C_A,\mathcal H\!om(\varphi^*\EE,\EE))$ has rank one over $A$.
It is finite by properness and torsion-free since the Hom sheaf is
locally free. Pick a generator $\psi$ of this free rank-one module.

\begin{lemma}\label{odd:rankone}
The reduction $\psi_0$ has rank one. Let $L\subset E_0$ be its saturated
image. Then $\deg L<0$, and the restriction $\varphi^*L\to L$ is nonzero
with a positive zero divisor. In particular
$\chi=\psi\circ\varphi^*\psi$ has nonzero reduction and its reduction
vanishes at some closed point $P$ of $C$.
\end{lemma}
\begin{proof}
The multiplication-by-$t$ sequence injects the reduction of the Hom
module into sections of the reduced sheaf. Hence $\psi_0\ne0$.
Rank two would make its determinant a nonzero constant and identify
the unstable $\varphi^*E_0$ with $E_0$. Thus $\psi_0$ has rank one.
Stability gives $\deg L<0$, while the saturated kernel has positive
degree. If $\varphi^*L$ lay in that kernel, the two saturated lines
would be equal, contradicting their degrees. Its map to $L$ is
therefore nonzero and has zero divisor of degree $(B-1)(-\deg L)>0$.
The reduction of $\chi$ factors through this map, proving the claim.
\end{proof}

Fix a point $P$ of this divisor. Enlarge constants and iterate $\chi$
until $P$ and a local parameter are defined over the fixed finite field.
Keep the name $\chi$ and write $b$ for the new Frobenius degree.
The parameter then pulls back to its $b$th power.
At the generic point each new factor acts nontrivially on the relevant
line, so the reduction remains nonzero with saturated image $L$.
It still vanishes at $P$.

\begin{lemma}\label{odd:h1nonzero}
Every nonzero rank-one map from a vector bundle to the stable degree-zero
bundle $E_0$ induces a nonzero map on $H^1(C,-)$.
\end{lemma}
\begin{proof}
Let $L$ be the saturated image. The maps from the domain to its image
and then to $L$ are surjective on $H^1$. Indeed, the kernel has no
$H^2$ on a curve and the saturation quotient is torsion.
Thus the image we want is $\operatorname{im}(H^1(L)\to H^1(E_0))$.
Stability and Riemann--Roch give $h^1(E_0)=2g-2$, where $g=g(C)$.
Also $h^1(L^{-1})=h^0(\omega_CL)\le g-1$ since
$\deg(\omega_CL)\le2g-3$, by Clifford's theorem in the special case
and Riemann--Roch otherwise. The sequence
$0\to L\to E_0\to L^{-1}\to0$ now gives image dimension at least $g-1>0$.
\end{proof}

\begin{theorem}\label{odd:longtorsion}
Fix $r>2g-2$ and $K\ge1$. For arbitrarily large Frobenius powers
$q=p^e$ there is a surjection
\[
 H^1(C_A,F_{\abs}^{e*}\EE(rP))
       \twoheadrightarrow A/(t^{Kq}).
\]
The module on the left is finite torsion over $A$. The point $P$ and
the twist $rP$ are independent of $e$.
\end{theorem}
\begin{proof}
Form the length-$n$ product
\[
 \chi_n=\chi\,\varphi_b^*\chi\cdots
              \varphi_b^{(n-1)*}\chi,
\]
where $\varphi_b$ fixes $t$. In a coefficient of $t^j$, at most $j$
factors contribute positive powers of $t$. At least $n-j$ remaining factors
vanish at $P$, with distinct Frobenius weights. Every matrix entry of
that coefficient therefore vanishes to order at least
\[
 1+b+\cdots+b^{n-j-1}=\frac{b^{n-j}-1}{b-1}.
\]
For fixed $K,r$, choose $n$ so that this order is at least $r$ whenever
$j<K$. Dividing by the equation of $rP$ modulo $t^K$ gives
\[
 \varphi_b^{n*}\EE(rP)\longrightarrow\EE/t^K\EE.
\]
Its reduction has rank one and acts nontrivially on $H^1$ by
\cref{odd:h1nonzero}. Apply the free-target argument of \cref{tc:long},
now modulo $t^K$. Since $H^0(E_0)=0$, $H^1(C_A,\EE)$ is free.
Base change lifts a closed-fiber class whose image has a unit
coordinate, giving a quotient $A/(t^K)$.

Set $q=b^n$. The flat coefficient change $t\mapsto t^q$ converts
curve Frobenius to absolute Frobenius and takes this quotient to
$A/(t^{Kq})$. The external twist $rP$ stays fixed.
As in \cref{tc:periodic}, generic periodicity gives geometric strong
semistability. Over the geometric generic field, the two Frobenius
maps differ by an automorphism of the constants, which preserves
slopes. Thus $r>2g-2$ gives vanishing of generic $H^1$ by duality.
The integral $H^1$ is finite by properness, hence torsion.
\end{proof}

\subsection{A pair discrepancy in every odd characteristic}
\label{odd:pair}

Put $\delta=g-1$. After finite constant extension, pick a theta
characteristic $\theta$ and a rational point $Q_0$. We use only
$\theta^2\simeq\omega_C$ and $\deg\theta=\delta$.
Neither effectivity of $\theta$ nor $\omega_C=\OO_C(2\delta P)$
is required.

\subsubsection{Uniform slope bounds and the section ring}

\begin{lemma}\label{odd:slopes}
The slopes of $\Sym^jE_0$ and of its dual lie between $-j\delta/2$
and $j\delta/2$.
\end{lemma}
\begin{proof}
Let $L_+$ be the positive Harder--Narasimhan line at the first unstable
Frobenius pullback of $E_0$. Its second fundamental form is nonzero.
Otherwise Cartier descent would give a positive-degree line in the
preceding semistable bundle \cite[Theorem~5.1]{Katz70}.
The map $L_+\to L_+^{-1}\otimes\omega_C$ therefore gives
$2\deg L_+\le2\delta$. Further pullbacks preserve this two-line
Harder--Narasimhan filtration, since any other line maps to the negative
quotient.

At this first unstable stage, $\Sym^jE_0$ pulls back to a bundle with
line factors $L_+^{j-2i}$, $0\le i\le j$. Its maximal slope is at most
$j\delta$. Divide by the Frobenius degree, which is at least $p$, to
bound the original slopes by $j\delta/p\le j\delta/2$.
Apply the same argument to the dual for the lower bound.
\end{proof}

Set
\[
 Y=\PP_{C_A}(\EE),\qquad
 L=\OO_Y(1)\otimes\pi^*\theta^4,
 \qquad S=\bigoplus_{d\ge0}H^0(Y,L^d).
\]
With $\pi_*\OO_Y(j)=\Sym^j\EE$ we have $\omega_{Y/A}=\OO_Y(-2)\theta^2$.
The twist $\theta^4$ gives relative ampleness, global generation and
\begin{equation}\label{odd:positivevanish}
 H^1(Y,L^j)=0\ (j\ge1),\qquad
 H^2(Y,L^j)=0\ (j\ge0).
\end{equation}
These assertions follow as in \cref{tc:cone}, with the following
slope estimates. At the first unstable stage of degree $q$, both
line factors become positive after twisting by $\theta^{4q}$.
This proves ampleness, which descends under finite Frobenius.
For every geometric point $Q$ we have
$\mu_{\min}(E_0\theta^4(-Q))\ge7\delta/2-1>2\delta$.
For $j\ge1$, the minimum slope of $\Sym^j E_0\theta^{4j}$ is at least
$7j\delta/2>2\delta$. Duality gives the required curve $H^1$
vanishings. Projective-bundle cohomology gives $H^2(Y,L^j)=0$ for
$j\ge0$. Base change and Nakayama give generation and vanishing over $A$.

We also need a generically separable map defined by three sections.
First $L_0$ is very ample. For a length-two subscheme $Z\subset C$,
the dual of $H^1(E_0\theta^4(-Z))$ is
$H^0(E_0^*\theta^{-2}(Z))$. Stability and slope $2-2\delta\le0$
make this zero, including in the equality case. Hence $E_0\theta^4$
separates length-two subschemes, and its tautological line separates
points and tangents on the ruled surface.

Pick a general triple $h,a,b$ on this surface. It has no common zero.
Very ampleness makes first-jet evaluation onto the three-dimensional
jet space at each point. The three jets form a matrix, and rank at
most one has codimension four. Varying the point on a surface still
leaves a proper bad locus of triples. Thus we may require differential
rank at least one everywhere. Require a nonzero jet determinant at
one fixed point for generic \'etaleness, and $h$ nonzero over $Q_0$.
These open conditions have a solution after finite constant extension.
Lift the sections using $H^1(Y_0,L_0)=0$. Their basepoint and rank-zero
loci are proper over $A$ and miss the closed fiber, hence are empty.
The map $Y\to\PP^2_A$ is finite because an ample $L$ cannot be trivial
on a positive-dimensional fiber. Thus $S$ is finite over $A[h,a,b]$.

Now apply the Koszul argument of \cref{tc:cone} using
\eqref{odd:positivevanish}. It gives
\begin{equation}\label{odd:gen2}
 S_d=(h,a,b)S_{d-1}\quad(d\ge3),\qquad
 S_{m+2}\subseteq(h,a,b)^m.
\end{equation}
We will use this bound for the coefficients. Normal generation in
degree one is unnecessary. The full section ring is normal by the
argument of \cref{tc:cone}. Put
\[
 R=\widehat{S_{(t,S_+)}},\qquad \JJ=(h,a,b)R.
\]
This is a complete excellent $F$-finite normal domain of dimension
four, finite over $k[[t,h,a,b]]$. The regularity argument of
\cref{tc:cone} applies to $R_h$. Before completion $S_h$ is Laurent
polynomial over the regular affine $Y_h$, and the formal fibers are
regular by excellence. Going down gives height two for two independent
linear combinations of $h,a,b$ and height three for $\JJ$.

\subsubsection{The marked cohomology class}

Write $\mathcal D_j=(\Sym^j\EE)^\vee$. Since $h$ is nonzero over
$Q_0$, take $h=X$ as one local fiber coordinate and $Y_f$ as the other.
For a parameter $x$ at $Q_0$ use the principal part
\[
 x^{-2\delta}X^{-3}Y_f^{-3}.
\]
It gives a class
\[
 \eta_0\in H^2(Y,\omega_{Y/A}L^{-4})
       =H^1(C_A,\mathcal D_4\theta^{-14}).
\]
Its reduction is nonzero by the principal-parts sequence. Indeed,
after adding $2\delta Q_0$ the special maximum slope is at most
$2\delta-14\delta+2\delta=-10\delta<0$, so the boundary is injective.
The untwisted-by-the-pole special bundle also has zero $H^0$.
As in \cref{tc:principal}, its integral $H^1$ is therefore free and
$\eta_0$ is primitive.

Write $W_S$ for the graded canonical module and $W$ for its completed
localization. The punctured-cone calculation in \cref{tc:principal}
gives
\[
 (W_S)_j=H^0(Y,\omega_{Y/A}L^j).
\]
Top local duality gives
\[
 H^4_{\mm}(W)^\vee=\Hom_R(W,W)=R,
 \qquad H^4_{\mm}(W)=E_R.
\]
Indeed the only hyper-Ext term in total degree $-4$ is
$\Hom(W,H^{-4}(D_R))$, and normality gives $\End_R(W)=R$.
Thus Cohen--Macaulayness is unnecessary here.
Apply $H^1_{(t)}$ to relative top local cohomology. Primitivity gives
\[
 \eta=\eta_0/t\in E_R.
\]

\begin{theorem}\label{odd:pairgap}
With this notation,
\[
 \eta\in0_{E_R}^{*\JJ^{7/2}}
       \setminus0_{E_R}^{*\fg,\JJ^{7/2}}.
\]
\end{theorem}
\begin{proof}
Fix $q=p^e$ and $m_q=\lceil7q/2\rceil=(7q+1)/2$.
The ratio $14/4$ of the base twists determines this exponent.
Multiplying $F^e\eta_0$ by a degree-$m_q$ product and by $h$ gives
second cohomology of
\[
 \OO_Y(-6q+m_q+1)\theta^{-14q+4m_q+4}
       =\OO_Y(-6q+m_q+1)\theta^6.
\]
When the fiber degree is at least $-1$, this cohomology vanishes.
Otherwise it is $H^1$ of a dual symmetric power twisted by $\theta^6$.
Generic periodicity passes to the symmetric power and its dual, so
the slope argument of \cref{tc:periodic} gives geometric semistability.
Since $6\delta>2g-2$, generic $H^1$ vanishes. The integral module is
$t$-torsion and disappears under $H^1_{(t)}$.

The \v Cech comparison is the one in \cref{tc:pair}. On the punctured
cone, tensor Frobenius of the canonical module is its $q$th power.
The kernel and cokernel of its map to the reflexive hull have support
on the one-dimensional vertex section. They contribute no fourth local
cohomology. Since top \v Cech cohomology commutes with tensor
Frobenius, we obtain
\begin{equation}\label{odd:bigpair}
 h\JJ^{m_q}\eta^{[q]}=0\qquad(q\gg0).
\end{equation}
The degree-$m_q$ products generate $\JJ^{m_q}$ also after completion,
so the multiplier $h$ works for big pair closure.

For a finite witness, we will test by a power of $h$. Fix $D\ge1$ and put
\[
 d_q=m_q+2=\frac{7q+5}{2},\qquad
 n_{q,D}=6q-d_q-D-2=\frac{5q-9}{2}-D,
\]
\[
 M_{q,D}=H^1(C_A,\mathcal D_{n_{q,D}}\theta^{4D+10}).
\]
For large $q$, the coefficient map
\begin{equation}\label{odd:coeffsurj}
 S_{d_q}\longrightarrow M_{q,D},\qquad
 g\longmapsto h^DgF^e\eta_0
\end{equation}
is surjective. To see this, use $h=X$ near $Q_0$. For each
$0\le j\le n_{q,D}$ the monomial
\[
 X^{3q-1-D-j}Y_f^{3q-1-n_{q,D}+j}
\]
has degree $d_q$ and takes $X^DX^{-3q}Y_f^{-3q}$ to the $j$th
fiber-cohomology basis vector. Both exponents are nonnegative for
large $q$. To prescribe the coefficients along $2\delta qQ_0$, subtract
that divisor from the source bundle. Its special minimum slope is
at least
\[
 \delta\left(\frac72d_q-2q\right)
       =\delta\frac{41q+35}{4}>2\delta.
\]
Thus global sections give all the coefficient jets. Adding the same
pole on the target gives special minimum slope at least
\[
 \delta\left(-\frac12 n_{q,D}+4D+10+2q\right)
       =\delta\left(\frac{3q+49}{4}+\frac92D\right)>2\delta.
\]
Both bounds exceed $2g-2$. Duality, reduction and Nakayama give the
two integral $H^1$ vanishings, and the divisor sequences prove
\eqref{odd:coeffsurj}. Every such $g$ lies in $\JJ^{m_q}$ by
\eqref{odd:gen2}.

We next apply the multiplication argument of \cref{tc:pair}, with
$b_q=n_{q,D}-q\ge0$ and twist $\theta^2$. Riemann--Roch gives generic
Euler characteristic $(b_q+1)\delta>0$, so pick a nonzero section of
$\Sym^{b_q}\EE\otimes\theta^2$. Clear denominators and divide out the
largest common power of $t$. It is now nonzero on both fibers and its zero
scheme is finite over $A$, being proper with finite fibers.
Multiply the Frobenius monomials by this section to get
\[
 F_{\abs}^{e*}\EE\otimes\theta^{-2}
      \longrightarrow\Sym^{n_{q,D}}\EE.
\]
Off the zero scheme the two multiplied monomials are independent.
Dualizing, using $\EE^\vee\simeq\EE$, and twisting by $\theta^{4D+10}$
gives a surjection
\[
 M_{q,D}\twoheadrightarrow
 H^1(C_A,F_{\abs}^{e*}\EE\otimes\theta^{4D+12}).
\]
because the sheaf cokernel has finite support over $A$ and hence zero
$H^1$, while the kernel has zero $H^2$. For this $D$, pick $r>2g-2$
so large that $\OO_C(rP)\theta^{-(4D+12)}$ has a nonzero section.
Multiplication gives another $H^1$-surjection onto
$H^1(F_{\abs}^{e*}\EE(rP))$. The twist is fixed before $q$ varies.
For every fixed $K$, \cref{odd:longtorsion} therefore gives arbitrarily
large $q$ with
\begin{equation}\label{odd:mqquot}
 M_{q,D}\twoheadrightarrow A/(t^{Kq}).
\end{equation}

Suppose $\eta$ had a finite pair witness. Write
$\eta_0=w/(hab)^{N_0}$ in relative top cohomology. By
\cref{tc:finite-stage} we can pass to one fixed \v Cech stage
\[
 W_S/(t^N,h^N,a^N,b^N)W_S
\]
with representative $v_N=t^{N-1}(hab)^{N-N_0}w$, increasing $N$ if
needed. These stages and their Frobenius transforms have finite length,
so completion and localization preserve their relations.
Fix $h^D\in\tau_b(R)$ using regularity of $R_h$.
For $g\in\JJ^{m_q}$, the pair relation puts $g v_N^{[q]}$ in ordinary
tight closure of zero. Indeed it applies at further powers $q'$ since
$q'\lceil(7/2)q\rceil\ge\lceil(7/2)qq'\rceil$.
Thus $h^Dg v_N^{[q]}=0$.

As in \cref{tc:pair}, divide by $(hab)^{Nq}$ in relative top
\v Cech cohomology. The $h^{Nq},a^{Nq},b^{Nq}$ terms are boundaries,
so we get
\[
 t^{(N-1)q}\alpha\in t^{Nq}M_{q,D}
 \qquad\text{for every }\alpha\in M_{q,D},
\]
by \eqref{odd:coeffsurj}. Now choose $K>N$ and then $q$ satisfying
\eqref{odd:mqquot}. A class $\alpha$ mapping to $1$ would force
$t^{(N-1)q}\in t^{Nq}A/(t^{Kq})$, which is impossible.
The stage $N$ and test exponent $D$ were fixed before this choice.
Hence the finite witness cannot exist.
\end{proof}

\subsection{Transfer to ordinary tight closure}
\label{odd:ordinary}

Write $R_0$ for the ring of \cref{odd:pair} and $k_0$ for its finite
coefficient field. The exponent $7/2$ leads us to a double cover
with five linear factors. Adjoin ten independent residue parameters
$\alpha_i,\beta_i$, $1\le i\le5$, and put
\[
 A'=\widehat{R_0[\boldsymbol\alpha,\boldsymbol\beta]_
                  {\mm R_0[\boldsymbol\alpha,\boldsymbol\beta]}},
 \qquad k'=k_0(\boldsymbol\alpha,\boldsymbol\beta).
\]
Take the double cover
\begin{equation}\label{odd:doublecover}
 \ell_i=h+\alpha_i a+\beta_i b,
 \qquad F=\prod_{i=1}^5\ell_i,
 \qquad T=A'[z]/(z^2-F).
\end{equation}
These parameters enlarge the coefficient field. The maximal ideal is
still the extension of that of $R_0$.

For $q=p^e$ set $n=(q-1)/2$ and $c=(p-1)/2$. Every base-$p$ digit
of $n$ is $c$. At each digit in a row, the $\alpha_i,\beta_i$ exponents
determine the $h$-exponent. The multinomial coefficient is nonzero
since $c<p$. Thus the coefficient ideal of $F^n$ is
\[
 \prod_{j=0}^{e-1}(\JJ^{5c})^{[p^j]}
       =\JJ^{5(q-1)/2},
\]
by repeated application of \cref{tc:carry}. The additional factor
$\ell_1^q$ gives one high digit in the first row. All lower exponents
there are less than $q$, so choices still give distinct parameter
monomials. Hence
\begin{equation}\label{odd:coefficientideal}
 \operatorname{coeff}(\ell_1^qF^{(q-1)/2})
  =\JJ^{[q]}\JJ^{5(q-1)/2}
  =\JJ^{(7q-5)/2}
  =\JJ^{\lceil7q/2\rceil-3}.
\end{equation}
For the middle equality, a monomial of degree $(7q-5)/2$ in three
generators has an exponent at least $q$. The resulting exponent is
three less than the pair exponent, which we will supply with $h^3$.

\begin{lemma}\label{odd:covergeometry}
The ring $T$ is a complete excellent $F$-finite normal local domain of
dimension four.  Its localization $T_h$ is strongly $F$-regular.
\end{lemma}
\begin{proof}
Before completion, work on $D(h)$. On $\ell_i=0$ one of $a,b$ is a
unit, so solve for $\alpha_i$ or $\beta_i$. For two rows we solve
in independent parameters. Their quotients are therefore regular
localizations of polynomial algebras over $(R_0)_h$.
Three rows cannot vanish after coefficient-field localization, since
their determinant is nonzero in $k'$ and would force $h=a=b=0$.
Excellence preserves regularity of the base and row quotients under
completion. Thus the branch divisor has simple normal crossings
on $D(h)$, with at most two rows through a point.

The local cover is \'etale away from the branch, regular over one row,
and of the form $z^2=xy$ over two rows after an \'etale unit-root
extension. Apply the direct-summand construction of \cref{tc:cover}
with two replacing three. Since $p$ is odd, it proves strong
$F$-regularity on $D(h)$.

Going down from $k'[[t,h,a,b]]$ gives height two for $(h,\ell_i)$
and for any two distinct rows. Thus the height-one points over $h$
are \'etale. Each nonunit row has a height-one divisor by the principal
ideal theorem. It lies on $D(h)$, has multiplicity one, and occurs
in no other row. Hence $F$ has odd valuation and is not a square
in $\Frac A'$, so $T$ is a domain. We have checked $R_1$, and
finite flatness over $A'$ gives $S_2$. This proves normality.
The finite monic extension has local closed fiber and gives the stated
completeness, dimension, excellence and $F$-finiteness.
\end{proof}

\begin{theorem}\label{odd:ordinarygap}
For every odd prime $p$, the ring in \eqref{odd:doublecover} satisfies
\[
 \tau_b(T)\subsetneq\tau_{\fg}(T).
\]
It is not $F$-pure.
\end{theorem}
\begin{proof}
The coefficient-of-$z$ pairing is perfect, with matrix
$\begin{psmallmatrix}0&1\\1&0\end{psmallmatrix}$ on $(1,z)$.
Finite coinduction gives $E_T\simeq T\otimes_{A'}E_{A'}$ as in
\cref{tc:ordinary}. Take
\[
 \xi=z\ell_1\eta\in E_T.
\]
For odd $q$, $\xi^{[q]}=z\ell_1^qF^{(q-1)/2}\eta^{[q]}$.
The coefficient identity \eqref{odd:coefficientideal} and
\eqref{odd:bigpair} give $h^4\xi^{[q]}=0$ for all large $q$.
Here $h^3$ supplies the missing ideal powers and the remaining $h$
is the multiplier from the big pair relation.

Suppose a finite module witnessed this closure. By \cref{tc:scalar-extension}
its generators have both coordinates in $N_0\otimes k'$ for one
finite-length $R_0$-submodule $N_0\subset E_{R_0}$. Enlarge $N_0$
to contain $\eta$, so the witness persists in $T\otimes_{A'}(N_0\otimes k')$.
By \cref{odd:covergeometry} and \cite[Proposition~3.23(ii),(iii)]{Schwede11}
a fixed $h^D$ tests ordinary closure over $T$.
Test the Frobenius relation and take its $z$-coefficient to get
\[
 h^D\ell_1^qF^{(q-1)/2}\eta^{[q]}=0
 \quad\text{in }F_{A'}^e(N_0\otimes k').
\]
By \cref{tc:scalar-extension} we can write the module on the right as
\[
 F_{A'}^e(N_0\otimes k')
       =F_{R_0}^e(N_0)\otimes_{k_0}k'.
\]
also over the imperfect field $k'$. Its coefficients lie in the
finite-dimensional $k_0$-space $F_{R_0}^e(N_0)$. Independence of the
parameter monomials and \eqref{odd:coefficientideal} therefore give
\[
 h^D\JJ^{\lceil7q/2\rceil-3}\eta^{[q]}=0
       \quad\text{in }F_{R_0}^e(N_0)
\]
for all $q$. The same multiplier then works at exponent
$\lceil7q/2\rceil$ in the fixed module $N_0$, contradicting
\cref{odd:pairgap}. Thus $0_{E_T}^{*\fg}\subsetneq0_{E_T}^*$.
Matlis duality over the complete ring $T$ recovers submodules of $E_T$
from their annihilators, giving the strict test-ideal inclusion.

Finally, if $T$ were $F$-pure, purity of the coefficient extension and
freeness of the monic cover would descend it to $R_0$.
Descend through completion and localize at the generic homogeneous
vertex. The evaluation ideal
$\{\phi(F_*1):\phi\in\Hom(F_*S_K,S_K)\}$ is homogeneous for the
fractional grading on $F_*S_K$. If it is the unit ideal at the vertex,
it contains a nonzero constant, yielding a graded splitting.
This splits $Y_{k((t))}$ and, after pushing forward along $\pi$, its
genus-$g\ge2$ base curve. But $H^0(C,\omega_C^{1-p})=0$,
which proves the final assertion.
\end{proof}

\bibliographystyle{skalpha.bst}
\bibliography{Splinters_References}
\end{document}